\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftexversion\usepackage[utf8]{inputenc}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern}\usepackage[expansion=false]{microtype}
\usepackage[a4paper,margin=2.45cm]{geometry}
\usepackage{amsmath,amssymb,mathtools,booktabs,tabularx,array}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning}
\usepackage[colorlinks=true,linkcolor=red!65!black,citecolor=blue!75!black,urlcolor=green!45!black]{hyperref}
\hypersetup{pdftitle={Small Almkvist--Zudilin Coefficients, Moving Indices and Isolated Equalities},pdfauthor={Santiago Pineda Montoya and Vedran Men\dj u\v{s}i\'c}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{introtheorem}{Theorem}

\theoremstyle{remark}

\title[Small coefficients and isolated equalities]{Small Almkvist--Zudilin Coefficients, Moving Indices and Isolated Equalities}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\address[S. Pineda Montoya]{Independent Researcher, Medell\'in, Colombia}
\email{sapinedamoscience@gmail.com}
\author[V. Men\dj u\v{s}i\'c]{Vedran Men\dj u\v{s}i\'c}
\address[V. Men\dj u\v{s}i\'c]{Independent Researcher}
\email{vedranmendusic@gmail.com}
\date{December 26, 2026. Revised and extended from Hexagon 2612.08046v1}
\ifdefined\pdfglyphtounicode\input{glyphtounicode}\pdfgentounicode=1 \pdfglyphtounicode{Eth}{0110}\fi
\begin{document}\raggedbottom
\begin{abstract}
How often can an Almkvist--Zudilin number be as small as a combination
of earlier coefficients? We allow moving indices and polynomially
growing total weight. A logarithmic separation suffices for at most
three occurrences in $[X,X^3]$ at large $X$. Iterating the full
determinant inequality gives an upper bound with leading coefficient
$1/\log\lambda$ in front of $\log\log X$, where $\lambda^3=\lambda+2$
and $\lambda>1$. We prove that $1$ is the only positive solution of
$a_{3n}=a_n$ through $10^{20000000}$. A convergent inverse factorial
expansion gives equivalent, exponentially narrow intervals for an
individual solution, a two-sided Farey test and nested algebraic
bounds with a finite stopping rule. Uniqueness beyond the verified
range remains open.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}\tableofcontents

\section{Introduction}
For $n\ge0$ let
\begin{equation}\label{d:eq:Adelta-sum}
 a_n=A_\delta(n)=\sum_{0\le3j\le n}(-1)^j3^{n-3j}\frac{(n+j)!}{(n-3j)!(j!)^4}.
\end{equation}
The initial terms are $a_0=1$, $a_1=3$ and the recurrence is
\begin{equation}\label{d:eq:Adelta-rec}
 (n+1)^3a_{n+1}=(2n+1)(7n^2+7n+3)a_n-81n^3a_{n-1}\quad(n\ge1)
\end{equation}
in the normalization of \cite[\S1.1]{Gorodetsky2023}.
Set $D(n)=a_{3n}-a_n$ for $n\ge1$. We have $a_3=27-24=3$.
\begin{conjecture}\label{conj:ternary-unique}
The only positive integer satisfying $D(n)=0$ is $1$.
\end{conjecture}

The two dominant singularities have equal modulus. Their contributions
can cancel, so exponential growth of the envelope alone cannot exclude
one equality. We study separately the spacing of small coefficients and
the precision required to decide one candidate. Write $\log$ for the
natural logarithm and $\log_9 x=\log x/\log9$.
\begin{introtheorem}\label{intro:adaptive}
Fix $A>0$, $B\ge0$ and $\epsilon>0$. At each positive integer $l$
allow any finite family of integers $d_{lj}$ and complex coefficients
$c_{lj}$ satisfying
\[
 0\le d_{lj}\le l-(B+6+\epsilon)\log_9 l,\qquad
 \sum_j|c_{lj}|\le A l^B.
\]
For all sufficiently large $X$, at most three indices $l\in[X,X^3]$
admit even one such choice with
\[
 \left|a_l-\sum_j c_{lj}a_{d_{lj}}\right|
                    \le\tfrac12\,9^l l^{-15/2}.
\]
Their number up to $X\ge3$ is bounded by
$\log\log X/\log\lambda+O_{A,B,\epsilon}(1)$, where $\lambda>1$
is the real root of $\lambda^3=\lambda+2$.
\end{introtheorem}
Theorem~\ref{th:weighted-gap} proves this using a weighted envelope
which also permits mixtures of short and long gaps. In particular
the number of positive solutions of $D(n)=0$ up to $X$ is at most
$\log\log(3X)/\log\lambda+O(1)$.

\begin{introtheorem}\label{intro:phase}
There are no solutions in $1<n\le10^{20000000}$. For every further
solution, put $q=6n+1$, $\xi=1/2+2\arcsin(1/3)/\pi$ and
$\kappa=11\sqrt2/(16\pi)$. There is an integer $p\equiv3n\bmod2$ with
\[
 -7\kappa q^{-4}<\xi-p/q-\kappa q^{-2}<-6\kappa q^{-4}.
\]
In lowest terms $p/q$ is a convergent from below.
\end{introtheorem}
The interval follows from Corollary~\ref{cor:window} and the finite
range from Theorem~\ref{thm:phase-extension}. Theorem~\ref{thm:beta-window}
gives equivalent tests after accounting for the smaller coefficient.
Theorems~\ref{thm:farey-exact} and~\ref{thm:one-sided-test} give two
ways to perform the comparison.

\subsection*{Scope and precedents}
The joint preprint \cite{parentC} contains the determinant argument
for fixed dilations, the phase calculation, the first exclusion
through $10^{10000000}$ and the four-point gap. We retain these proofs.
Corollary~\ref{cor:lambda-four-point} records the counting constant
for fixed dilations. The same constant in Theorem~\ref{intro:adaptive}
now controls a union over moving indices, weights and small residuals.
We also give the single-index tests and the larger exclusion range. The last bound uses finite computations with
directed error control. Projected arithmetic periods and the extraction
of Iwasawa invariants from a transfer do not enter.

\subsection*{Proof strategy and dependencies}
The first argument treats the two characteristic roots together.
Eliminating the phase from four near-cancellations gives a growth
inequality for successive denominators. A second argument keeps the
phase and locates one near-cancellation relative to a convergent.
Its finite part checks the initial range and both sides of the
continued fraction tail. The convergent expansion also gives tests
at any single index.

\begin{figure}[htbp]\centering
\begin{tikzpicture}[node distance=6mm and 4mm,
 bin/.style={draw,rounded corners,align=center,font=\footnotesize,
 text width=.27\linewidth,minimum height=14mm},arr/.style={-{Stealth}}]
\node[bin] (a) {Recurrence and phase\\\ref{thm:deltadoublelogV}, \ref{thm:phase-convergents-R7}};
\node[bin,right=of a] (b) {Centered expansion\\four-point gap \ref{thm:four-point-gap}};
\node[bin,right=of b] (c) {Moving combinations\\Theorem~\ref{th:weighted-gap}};
\node[bin,below=of a] (d) {Initial exclusion\\\ref{thm:uniform-cubic-certificate}};
\node[bin,below=of b] (e) {Displaced convergent\\\ref{cor:window}};
\node[bin,below=of c] (f) {Finite extension\\\ref{thm:phase-extension}};
\node[bin,below=of d] (g) {Inverse factorial series\\\ref{thm:beta-exact}};
\node[bin,below=of e] (h) {Equivalent windows\\\ref{thm:beta-window}, \ref{thm:beta-two}};
\node[bin,below=of f] (i) {Individual tests\\\ref{thm:farey-exact}, \ref{thm:one-sided-test}};
\foreach \s/\t in {a/b,b/c,a/d,b/e,d/e,e/f,g/h,e/h,h/i}
 \draw[arr] (\s)--(\t);
\draw[arr] (a.west)--++(-.32,0)|-(g.west);
\end{tikzpicture}
\caption{Routes from the recurrence to the spacing and individual
tests. An arrow indicates use of the construction or result.}
\label{fig:analytic-map}
\end{figure}

\section{A sparsity bound}
\subsection{A double logarithmic bound for exceptionally small coefficients}
\label{sec:deltasmallvaluesV}
All logarithms of positive real numbers in this subsection are natural.

\begin{theorem}\label{thm:deltadoublelogV}
For every sufficiently large real $X$, at most five integers
$n\in[X,X^{3/2}]$ satisfy
\begin{equation}\label{eq:deltasmallheightV}
              |a_n|\le 9^n n^{-82}.
\end{equation}
In particular the number of these indices up to $X$ is
$O(1+\log\log(3X))$.
For any fixed integers $b>d\ge1$, and fixed real $C>0$, one has
\[
 \#\{1\le n\le X: |a_{bn}|\le C |a_{dn}|\}
                           =O_{b,d,C}(1+\log\log(3X)).
\]
This applies in particular to the exact zeros of $a_{3n}-a_n$.
\end{theorem}

\begin{proof}
\emph{The complex solutions at large index.}
Let $u_n=n^{3/2}a_n/9^n$, and put
$\rho=(7+4\sqrt{-2})/9$, with $\sqrt{-2}=i\sqrt2$.
Dividing \eqref{d:eq:Adelta-rec} by $9^{n+1}(n+1)^{3/2}$ gives, for $n\ge2$,
\[
 u_{n+1}=c(1/n)u_n-d(1/n)u_{n-1},\quad
 c(t)=\frac{(2+t)(7+7t+3t^2)}{9(1+t)^{3/2}},\qquad
 d(t)=(1-t^2)^{-3/2}.
\]
Both functions are analytic near zero, with
$c(0)=\rho+\bar\rho$, $d(0)=1$ and
$c'(0)=d'(0)=0$. For any positive integer $K$ construct
$P_K(t)=1+\sum_{j=1}^K b_jt^j$ with coefficients in
$\mathbb Q(\sqrt{-2})$ such that
\begin{equation}\label{eq:deltaphaseequationV}
 \rho P_K\!\left(\frac{t}{1+t}\right)-c(t)P_K(t)
       +\bar\rho d(t)P_K\!\left(\frac{t}{1-t}\right)
                                =O(t^{K+2}).
\end{equation}
The constant and linear coefficients vanish for $P_0=1$. If the
left side for $P_{j-1}$ has coefficient $h_j$ at $t^{j+1}$, adding
$b_jt^j$ leaves every lower coefficient unchanged and adds
$j(\bar\rho-\rho)b_j$ to that coefficient.
Thus $b_j=-h_j/[j(\bar\rho-\rho)]$ is uniquely prescribed.

Let $U_n$ be the matrix with columns
$(\rho^nP_K(1/n),\rho^{n-1}P_K(1/(n-1)))^{\mathsf t}$ and its
complex conjugate. Its determinant tends to $\rho-\bar\rho\ne0$,
and both $U_n$ and its inverse are bounded for large $n$.
For the recurrence matrix $T_n$ with rows $(c(1/n),-d(1/n))$
and $(1,0)$, equation~\eqref{eq:deltaphaseequationV} gives
\[
              U_{n+1}^{-1}T_n U_n=I+O(n^{-K-2}).
\]
The products of the matrices on the right converge to an invertible
matrix. Indeed their norms have bounded products by summability of
$n^{-K-2}$. The products of their inverses satisfy the same bound after
discarding finitely many initial terms. Telescoping the products moreover
bounds the error after the $n$th term by
$O(\sum_{m\ge n}m^{-K-2})=O(n^{-K-1})$. The recurrence matrices are
invertible for $n\ge2$, and $(u_2,u_1)$ is nonzero. Conjugation
exchanges the columns of $U_n$ while preserving the real solution.
It follows that for some complex number $\gamma\ne0$,
\begin{equation}\label{eq:deltaphaseapproxV}
     u_n=2\operatorname{Re}\{\gamma \rho^n P_K(1/n)\}
                                      +O(n^{-K-1}).
\end{equation}

Fix $K=80$ and define $c_j^*=[t^j]\operatorname{Im}(\log P_K(t))/\sqrt2$
for $1\le j\le K$, using the power series logarithm at $P_K(0)=1$.
The notation $\operatorname{Im}$ on a series means taking the
imaginary part of each coefficient. Put $z(t)=\sum_{j=1}^{80}c_j^*t^j$.
The five coefficients required below are
\begin{equation}\label{eq:deltaphasecoeffV}
 (c_1^*,c_2^*,c_3^*,c_4^*,c_5^*)=
 \left(-\frac{11}{64},\,\frac{11}{128},\,
 \frac{22007}{98304},\,-\frac{24823}{65536},\,
 -\frac{65369683}{41943040}\right).
\end{equation}
Here are explicit coefficient rules to reproduce the calculation.
Set $c_i=[t^i]c(t)$, $d_i=[t^i]d(t)$,
and $b_0=1$. The coefficient of $t^i$ in
$(t/(1\pm t))^j$ is $(\mp1)^{i-j}\binom{i-1}{j-1}$ for $i\ge j\ge1$;
when $j=0$ it equals $\mathbf 1_{i=0}$. Substituting in
\eqref{eq:deltaphaseequationV} gives the displayed recurrence for
$b_j$. For example $c_2=31/36$, $d_2=3/2$ and
$b_1=-3/4-11\sqrt{-2}/64$. For $j\ge1$, the log coefficient
$\ell_j=[t^j]\log P_K(t)$ is obtained by
$\ell_j=b_j-j^{-1}\sum_{i=1}^{j-1} i\ell_i b_{j-i}$, from
$P_K' = P_K(\log P_K)'$.
These two rules give \eqref{eq:deltaphasecoeffV} with $j=1,\ldots,5$.

\emph{Integer points near the phase curve.}
Choose real arguments $\theta,\phi$ of $\rho,\gamma$, respectively.
Under \eqref{eq:deltasmallheightV} we have
$|u_n|\le n^{-80-1/2}$. By \eqref{eq:deltaphaseapproxV} and the
fact that $|P_K(1/n)|$ is bounded away from zero,
$n\theta+\phi+\arg P_K(1/n)$ is within $O(n^{-80})$ of a number of
the form $\pi(k+1/2)$, $k\in\mathbb Z$. This follows by dividing
the real part by its amplitude and applying the inverse sine on a
fixed neighborhood of zero. The Taylor expansion of the logarithm
has error $O(n^{-81})$ after degree $80$. With
$\alpha=\theta/\pi,\ \beta=\phi/\pi-1/2$ the associated integer $k$ therefore satisfies
\begin{equation}\label{eq:deltaphaseintegerV}
       (\pi/\sqrt2)(k-\alpha n-\beta)=z(1/n)+O(n^{-80}).
\end{equation}

We verify a nonzero coefficient that prevents six such integer points
from lying on one conic. For brevity in this calculation let
$A=c_1^*$, $B=c_2^*$, $C_*=c_3^*$ and
\[
 C_1=B/A,\qquad C_2=(C_*-B^2/A)/A^2,\qquad
 H(t)=t^{-1}z(t)-A-C_1z(t)-C_2z(t)^2 .
\]
These are rational numbers and an ordinary polynomial, since $z(0)=0$.
The coefficient of $t^3$ in $H$ equals $c_4^*-C_1c_3^*-2C_2AB=0$,
and the coefficient of $t^4$ is
\begin{equation}\label{eq:deltaphaseobstructionV}
 c_5^*-C_1c_4^*-C_2(2AC_*+B^2)
                    =-\frac{1162165633}{1038090240}\ne0 .
\end{equation}
The constant and first two coefficients of $H$ vanish by construction.

Suppose now that there are six distinct such indices $n_i$ in
$[X,X^{3/2}]$. Form the integer matrix with rows
$(n_i^2,n_i,1,k_i,k_i^2,n_i k_i)$, and denote its determinant by
$J$. Replacing $k_i$ by
$v_i=(\pi/\sqrt2)(k_i-\alpha n_i-\beta)$ in the last three columns
multiplies $J$ by the fixed nonzero scalar $(\pi/\sqrt2)^4$.
This follows from the polynomial changes of basis on
$1,n,k,n^2,nk,k^2$. Now subtract $A+C_1v_i+C_2v_i^2$ from the last
column, row by row, through elementary column operations. Write
$t_i=1/n_i$. By \eqref{eq:deltaphaseintegerV}, the resulting rows
are approximated by
\begin{equation}\label{eq:deltaconictableV}
              (n_i^2,n_i,1,z(t_i),z(t_i)^2,H(t_i)).
\end{equation}
The first three entries are exact, the fourth and fifth have error
$O(X^{-80})$, and the sixth has error $O(X^{-80+3/2})$.
Every entry is $O(X^3)$. Multilinearity of the determinant therefore
makes its total approximation error $O(X^{-80+3/2+15})=O(X^{-63})$.
The column bounds of \eqref{eq:deltaconictableV} are respectively
$O(X^3),O(X^{3/2}),1,O(X^{-1}),O(X^{-2}),O(X^{-4})$.
Their product tends to zero. Thus $|J|<1$ for large $X$.

It remains to exclude $J=0$. Multiply row $i$ of the approximating
matrix \eqref{eq:deltaconictableV} by $t_i^2$. Its entries become
values at $t_i$ of six polynomials with respective lowest exponents
$0,1,2,3,4,6$ and nonzero leading coefficients by
\eqref{eq:deltaphaseobstructionV}. The determinant as a polynomial
in $t_1,\ldots,t_6$ is alternating, hence is divisible by the
Vandermonde polynomial $\prod_{i<j}(t_j-t_i)$. Its lowest homogeneous
term after that division is a nonzero constant times $\sum_i t_i$.
Indeed the determinant with exponents $0,1,2,3,4,6$ has quotient a
symmetric homogeneous polynomial of degree one; it is nonzero since its
monomial terms are distinct. All remaining homogeneous terms have degree
at least two, so their sum is $O((\max_i t_i)^2)$ uniformly for
$0<t_i\le X^{-1}$. Hence the absolute value of the quotient is
at least $c\max_i t_i$ with $c>0$ independent of the indices.
As $n_i$ are distinct integers, $|t_i-t_j|\ge X^{-3}$.
Undoing the row scaling now shows that the determinant of
\eqref{eq:deltaconictableV} has magnitude at least
$c X^{-45-3/2}$, since $t_i\ge X^{-3/2}$ and
$\prod_i t_i^{-2}\ge1$. This is larger than the approximation
error $O(X^{-63})$ for sufficiently large $X$. It follows that $J$
is a nonzero integer of magnitude less than one, a contradiction.

Choose a fixed sufficiently large $X_0$ and iterate
$X_{j+1}=X_j^{3/2}$. At most five indices occur in each resulting
interval, and $\log X_j=(3/2)^j\log X_0$. This yields the asserted
double logarithmic count. Finally \eqref{eq:deltaphaseapproxV}
bounds $|a_{dn}|$ by $O_d(9^{dn}n^{-3/2})$. For $b>d$, this is
at most $9^{bn}(bn)^{-82}/C$ for large $n$, giving the last statement.
\end{proof}

\section{The phase and a finite exclusion theorem}
\subsection{The exact complex phase and ordinary continued fractions}
\label{sec:phase-convergents-R7}
Put $\theta=\arg((7+4i\sqrt2)/9)$, $\alpha=\theta/\pi$, and
$\xi=\alpha+1/2$. These are real numbers, with $0<\theta<\pi/3$.
Baryshnikov, Melczer and Pemantle \cite[Theorem~2.8 and Eq.~(2.4)]{BMPR7lacuna}
computed the leading conjugate amplitudes for the signed diagonal
$(-1)^n a_n$. We give a univariate derivation of their phase and use it
to obtain a necessary continued fraction condition for exact zeros.
\begin{theorem}\label{thm:phase-convergents-R7}
For the coefficient $\gamma$ of \eqref{eq:deltaphaseapproxV}, take
$\beta_\infty=\arg(\gamma)/\pi-1/2$. Then
$\beta_\infty\equiv\alpha/2+1/4\pmod1$.
\end{theorem}
\begin{proof}
\emph{The generating series.}
Let $A(z)=\sum_{n\ge0}a_nz^n$. Writing $n=l+3k$ in \eqref{d:eq:Adelta-sum} and summing in $l$ gives
\[
 A(z)=\frac{1}{1-3z}H(u(z)),\qquad u(z)=\frac{-256z^3}{(1-3z)^4},
 \qquad H(u)=\sum_{k\ge0}\frac{(4k)!}{(k!)^4}\left(\frac{u}{256}\right)^k.
\]
Indeed the sum in $l$ uses
$\sum_{l\ge0}\binom{l+4k}{4k}(3z)^l=(1-3z)^{-4k-1}$.
Comparison of successive coefficients identifies $H$ with
$\,{}_3F_2(1/4,1/2,3/4;1,1;u)$. Clausen's identity
\cite[Eq.~16.12.2]{DLMFClausen} gives
$H(u)={}_2F_1(1/8,3/8;1;u)^2$ near zero.
At $u=1$, the Gauss connection formula
(\href{https://dlmf.nist.gov/15.8.E4}{DLMF 15.8.4}) gives the continuation
of the last hypergeometric function before squaring as
$h_0(1-u)+(1-u)^{1/2}h_1(1-u)$, with analytic factors satisfying
\[
 h_0(0)=\frac{\Gamma(1/2)}{\Gamma(7/8)\Gamma(5/8)},\qquad
 h_1(0)=\frac{\Gamma(-1/2)}{\Gamma(1/8)\Gamma(3/8)}.
\]
Both are real and nonzero, using the square root that is positive below one
on the real axis. Thus the coefficient of $(1-u)^{1/2}$ in $H$ is real
and nonzero.

Write $\rho=e^{i\theta}$ and $z_0=1/(9\rho)$. Direct multiplication gives
\[
 1-u(z)=\frac{(1+z)^2(1-z/z_0)(1-z/\overline z_0)}{(1-3z)^4}.
\]
On the radius $z=t z_0$, $0<t<1$, the continuous argument
of $u(z)$ equals $\pi-3\theta-4\arg(1-3t z_0)$. The last argument
is positive and strictly increasing since $\operatorname{Im}z_0<0$.
At $t=1$ the displayed expression is zero: it is a multiple of $2\pi$
by $u(z_0)=1$, lies below $\pi$, and is greater than $-2\pi$ since
$3\theta<\pi$ and $0<\arg(1-3z_0)<\pi/2$. Thus the radial path stays
in the upper half $u$-plane and reaches the branch given by the connection
formula. Conjugation handles the other radius.

Within a circle of radius strictly between $1/9$ and $1/3$, the
pulled-back equation admits analytic continuation away from the inverse
images of $0,1,\infty$ and the critical points of $u$.
The critical points apart from $z=0$ have $z=-1$ or a pole,
as follows by differentiating $u$. The only relevant points other than
the regular germ at zero are therefore $z_0,\overline z_0$.
Slit such a disc radially outward from both of those points. The germ
at zero extends single-valuedly there by continuation (a small loop
at zero has trivial monodromy on this germ). Near $z_0$ the leading
nonanalytic term is $C(1-z/z_0)^{1/2}$. Writing $b=2h_0(0)h_1(0)$,
its coefficient satisfies
\[
 C^2=b^2\frac{(1+z_0)^2(1-z_0/\overline z_0)}{(1-3z_0)^6}
     =b^2\frac{81\sqrt2}{16}(-i\rho).
\]
The second equality follows by substituting $z_0=(7-4i\sqrt2)/81$.
The next nonanalytic term is of order $(1-z/z_0)^{3/2}$ and the
expansion at $\overline z_0$ is conjugate.
The multiple-singularity transfer theorem
\cite[Theorem~VI.5]{FStransfer}
now gives
\[
 n^{3/2}a_n/9^n=
 2\operatorname{Re}\!\left(\frac C{\Gamma(-1/2)}\rho^n\right)+O(n^{-1}).
\]
In \eqref{eq:deltaphaseapproxV} the coefficient $\gamma$ must
therefore equal $C/\Gamma(-1/2)$: applying the leading asymptotics at
$n$ and $n+1$ yields a two-by-two system with determinant
$\bar\rho-\rho\ne0$ and uniformly bounded inverse after unit rotations.
Since $\Gamma(-1/2)$ is nonzero real, the displayed square of $C$
shows $\arg\gamma=\theta/2-\pi/4\pmod\pi$. Subtracting $1/2$ after
division by $\pi$ proves the phase identity.

\end{proof}
\subsection{A uniform lower bound from a cubic phase and a congruence restriction}
\label{sec:uniform-cubic-certificate}

The following argument uses only the exact leading phase, the recurrence
and two finite integer tests. In particular it does not require a
high-degree reference polynomial.

\begin{theorem}\label{thm:uniform-cubic-certificate}
For every integer $10^7\le l\le 3\cdot10^{10000000}$,
\[
       |a_l|>\frac{9^l}{10^8 l^{5/2}}.
\]
Consequently the only positive integer $n\le10^{10000000}$ satisfying
$a_{3n}=a_n$ is $n=1$.
\end{theorem}
\begin{proof}
Put $u_l=l^{3/2}a_l/9^l$, $w=i\sqrt2$,
$\rho=(7+4w)/9$, $\alpha=\arg(\rho)/\pi$ and $\xi=1/2+\alpha$.
The leading coefficient $\gamma$ in the generating-function part of
the proof of Theorem~\ref{thm:phase-convergents-R7} satisfies
\[
 \frac{\arg\gamma}{\pi}-\frac12\equiv
       \frac{\alpha}{2}+\frac14\pmod1,
 \qquad |\gamma|^2=\frac{81\sqrt2}{32\pi^3}.
\]
Indeed the reflection formula for $\Gamma$ gives
$2h_0(0)h_1(0)=-4\sin(\pi/8)\sin(3\pi/8)/\pi=-\sqrt2/\pi$.
Taking absolute values in the formula for $C^2$ there and dividing by
$|\Gamma(-1/2)|^2=4\pi$ gives the second identity. In particular
$1/4<|\gamma|<1$.

\smallskip\noindent\emph{A uniform approximation with explicit constants.}
Use
\[
 P(t)=1-\frac{48+11w}{64}t
       +\frac{415+880w}{4096}t^2
       +\frac{96880+36337w}{262144}t^3 .
\]
For clarity, multiplying the residual in
\eqref{eq:deltaphaseequationV} by $9(1+t)^{3/2}$ makes the
coefficient at degree $j+k$ on input $t^j$ equal to
\[
 C_{j,k}=9\rho\binom{3/2-j}{k}
       +9\bar\rho(-1)^k\binom{-3/2-j}{k}-e_k,
 \qquad (e_0,e_1,e_2,e_3)=(14,21,13,3)
\]
with $e_k=0$ for $k>3$. Here $C_{j,0}=0$ and $C_{j,1}=-8jw$.
Starting with $b_0=1$, the three successive sums
$\sum_{h<j}b_h C_{h,j+1-h}$ for $j=1,2,3$ are
\[
   \frac{11}4-6w,\qquad
   -\frac{55}8+\frac{415}{256}w,\qquad
   -\frac{109011}{16384}+\frac{18165}{2048}w .
\]
Dividing each by $8jw$ gives the displayed coefficients $b_j$
of $P$. Thus the original residual $F$ vanishes through degree four.
For $b_j=x_j+y_jw$ one has
$\sum_{j=1}^3(|x_j|+2|y_j|)/31^j<1/20$ by substitution.
On $|t|\le1/32$ the arguments $t,t/(1+t),t/(1-t)$ have modulus
at most $1/31$, and $|c(t)|,|d(t)|<2$ by their explicit formulas
in the proof of Theorem~\ref{thm:deltadoublelogV}. Consequently
$|P-1|<1/20$ on the argument disc, $|F|<6$ on $|t|\le1/32$,
and the maximum principle gives $|F(1/l)|\le6(32/l)^5$.

Let $U_l$ have columns
$(\rho^l P(1/l),\rho^{l-1}P(1/(l-1)))^{\mathsf t}$ and its conjugate.
For $l\ge10^7$,
$|\det U_l|\ge8\sqrt2/9-2(2/20+1/400)>1$, so
$\|U_l^{-1}\|_\infty<3$. The recurrence matrix $T_l$ with first row
$(c(1/l),-d(1/l))$ and second row $(1,0)$ therefore satisfies
\[
 \|U_{l+1}^{-1}T_lU_l-I\|_\infty\le50(32/l)^5 .
\]
Indeed only the first row of $T_lU_l-U_{l+1}$ is nonzero and each
entry is bounded by $6(32/l)^5$. The sum of the matrix bounds from
$l$ to infinity is at most
$\varepsilon_l=50(1+l/4)(32/l)^5$, by integration.
The limiting product differs from $I$ in norm by at most
$\exp(\varepsilon_l)-1<2\varepsilon_l$. Acting on
$U_l^{-1}(u_l,u_{l-1})^{\mathsf t}$ it gives the limiting coefficient
pair $(\gamma,\bar\gamma)^{\mathsf t}$, identified by the two
successive leading terms as in Theorem~\ref{thm:phase-convergents-R7}.
The inverse product differs from $I$ by at most
$2\varepsilon_l/(1-2\varepsilon_l)<3\varepsilon_l$. Multiplying by
the first row of $U_l$ yields
\[
 |u_l-2\operatorname{Re}(\gamma\rho^l P(1/l))|
    <7\varepsilon_l |\gamma|,\qquad |u_l|<3|\gamma|,
 \qquad 7l\varepsilon_l<10^{-11}.
\]
The last inequality follows at $10^7$ by substitution, and its
left-hand side decreases thereafter.

\smallskip\noindent\emph{A necessary approximation for any small coefficient.}
Write $f_l=\operatorname{Im}\log P(1/l)/\pi$, using the logarithm
vanishing at $t=0$. The first two coefficients of $\log P$ are
$b_1$ and $b_2-b_1^2/2$. Thus, with $s=-11\sqrt2/(64\pi)$,
\[
 f_l=s/l-s/(2l^2)+\eta_l,\qquad
 |\eta_l|\le\frac{(32/l)^3}{10(1-32/l)}<\frac{3300}{l^3}.
\]
Here $|\log P(t)|\le-\log(19/20)<1/10$ on $|t|\le1/32$, so
Cauchy's coefficient bounds sum to the displayed geometric tail.
If $|u_l|\le10^{-8}/l$, the exact phase and
$|\sin(\pi v)|\ge2\min_{k\in\mathbb Z}|v-k|$ give an integer $k$
with
\[
 \left|(l+1/2)\alpha+1/4+f_l-k\right|
 \le\frac{10^{-8}/(l|\gamma|)+7\varepsilon_l}{4(19/20)}
 <\frac{1.1\cdot10^{-8}}l .
\]
Set $q=2l+1$, $p=2k+l$, and $\kappa=-4s$.
Since $q\xi-p=2((l+1/2)\alpha+1/4-k)$ and
$-2q f_l=\kappa+s/l^2-2q \eta_l$, it follows that
\[
 |q(q\xi-p)-\kappa|
 <2q\frac{1.1\cdot10^{-8}}l+\frac{|s|}{l^2}
       +\frac{6600q}{l^3}<5\cdot10^{-8}.
\]

\smallskip\noindent\emph{The integer certificate.}
Let $E=10000000$, $S=2^{7E+200}$, $M=6\cdot10^E+1$,
$B=10^{15}$ and $K=309483733679005$.
Use $\xi=1/2+2\arcsin(1/3)/\pi$, since
$1-2(1/3)^2=7/9$ and $0<\arg\rho<\pi/2$.
With MPFR at $7E+320$ bits, round $1/3$, its arcsine and all increasing
operations downwards, using an upward bound on $\pi$ in the denominator.
Reverse the directions for the upper endpoint. Rounding the results
outward to the grid $S^{-1}\mathbb Z$ gives consecutive numerators
$A,A+1$. Applying the same directed operations to
$11\sqrt2/(16\pi)$ gives $K<B\kappa<K+1$. These checks and
$10^{18}M^2<S$ are integer comparisons in the verifier.
Replacing $\xi$ by $x=A/S$ changes $q(q\xi-p)$ by less than
$10^{-18}$ for $q\le M$. In particular
$0<q(qx-p)<1/2$. For $p/q=P/Q$ in lowest terms,
$0<x-P/Q<1/(2q^2)\le1/(2Q^2)$. By Legendre's criterion the fraction
is a convergent from below. Explicitly, write
$x=[0;\lambda_1,\lambda_2,\ldots]$ and initialize
$(P_{-1}^{*},Q_{-1}^{*})=(1,0)$ and $(P_0^{*},Q_0^{*})=(0,1)$. Use
\[
 (P_j^{*},Q_j^{*})=\lambda_j(P_{j-1}^{*},Q_{j-1}^{*})+(P_{j-2}^{*},Q_{j-2}^{*})
 \qquad(j\ge1)
\]
until $Q_j^{*}>M$. For the matching fraction $P_j^{*}/Q_j^{*}=p/q$, write $q=gQ_j^{*}$ with
$g\ge1$. Its positive Euclidean remainder $R_j=Q_j^{*}A-P_j^{*}S$ gives
\[
       q(qx-p)=g^2 Q_j^{*}R_j/S .
\]
For completeness, the signed remainders start with $-S,A$ for
indices $-1,0$ and follow the same recursion as the convergent
columns. Their signs alternate, so $R_j$ at even $j$ is precisely
the positive remainder produced by Euclidean division at that step.

\smallskip\noindent\emph{A congruence restriction on the multiplier.}
Keep the unreduced numerator $p=2k+l$ and denominator $q=2l+1$.
Write $P_j=P_j^*$ and $Q_j=Q_j^*$ in the next calculation. Since
$p=gP_j$ and $q=gQ_j$, both $g$ and $Q_j$ are odd. Moreover
\[
 gQ_j=2l+1\equiv 2p+1=2gP_j+1\equiv2P_j+1\pmod4 .
\]
Multiplication by $Q_j$ gives
\begin{equation}\label{eq:phase-parity}
 g\equiv h_j:=Q_j(1+2P_j)\pmod4 .
\end{equation}
Here $h_j$ denotes the representative in $\{1,3\}$. Thus at each even
$j$ only one progression has to be tested, and none applies when $Q_j$
is even. We use the same recurrence reduced modulo four to compute both
coordinates.

\smallskip\noindent\emph{Verification of the quotient list.}
For a positive integer $a$ set $T(a)=\left(\begin{smallmatrix}a&1\\1&0\end{smallmatrix}\right)$.
Let $\lambda_1,\ldots,\lambda_N$ be the proposed positive partial
quotients after the initial zero. A balanced product tree gives
\[
 W_N=T(\lambda_1)\cdots T(\lambda_N)
 =\begin{pmatrix}Q_N&Q_{N-1}\\P_N&P_{N-1}\end{pmatrix}.
\]
The equality follows by the convergent recurrence, starting at the
identity matrix. The check $W_N^{-1}(S,A)^{\mathsf t}=(u,v)^{\mathsf t}$
with $u>v>0$ proves that the whole list is correct. Indeed each
backward step sends $(u,v)$ to $(\lambda u+v,u)$, whose Euclidean
quotient is $\lambda$ and whose remainder is $v$. The inverse uses
integer arithmetic since $\det W_N=(-1)^N$. This check is independent
of the use of truncated inputs to propose blocks of digits. Removing
rightmost factors until $Q_{n-1}\le M<Q_n$ certifies the number $n$ of
convergents under the bound. The verifier checks that $N\ge n+47$.

\smallskip\noindent\emph{Enclosures using the two continued-fraction tails.}
For even $j<n$, let $b_j=Q_{j-1}/Q_j$ and
$t_j=[0;\lambda_{j+2},\lambda_{j+3},\ldots]$, with the finite tail
of $x$. Put $y=\lambda_{j+1}+t_j$. From
$x=(P_jy+P_{j-1})/(Q_jy+Q_{j-1})$ and
$P_{j-1}Q_j-P_jQ_{j-1}=1$ one obtains
\[
 q(qx-p)=\frac{g^2}{\lambda_{j+1}+b_j+t_j}.
\]
To enclose these quantities use $D=10^{13}$. If $L/D\le z\le U/D$,
then $1/(a+z)$ belongs to the interval with integer endpoints
\[
 \left\lfloor\frac{D^2}{aD+U}\right\rfloor,\qquad
 \left\lceil\frac{D^2}{aD+L}\right\rceil
\]
in units of $1/D$. For $b_j$ start at $b_0=0$ and apply this rule
with $\lambda_1,\ldots,\lambda_j$ in order. For $t_j$ start with the
unknown tail in $[0,1]$ and apply it with
$\lambda_{j+47},\lambda_{j+46},\ldots,\lambda_{j+2}$ in that order.
Write $L_j,U_j$ for the sums of the respective endpoint integers of
the two intervals, each increased by $D\lambda_{j+1}$. Thus
\[
 \frac{g^2 BD}{U_j}\le Bq(qx-p)\le\frac{g^2 BD}{L_j}.
\]
Put $r_j=\lfloor\sqrt{\lfloor KU_j/(BD)\rfloor}\rfloor$.
Let $v_-$ be the largest positive integer at most $r_j$ in the progression
\eqref{eq:phase-parity}, or zero if none exists. Let $v_+=v_-+4$ if
$v_->0$ and $v_+=h_j$ otherwise. Every admissible $g$ satisfies $g\le v_-$
or $g\ge v_+$. For these alternatives, respectively, the verifier tests
\[
 K-\left\lceil\frac{v_-^2BD}{L_j}\right\rceil,\qquad
 \left\lfloor\frac{v_+^2BD}{U_j}\right\rfloor-(K+1),
\]
omitting the first test if $v_-=0$. When positive, each number is a lower
bound on $B|q(qx-p)-\kappa|$ in its alternative. The test includes
all admissible multipliers, even those with $gQ_j>M$.
The partial quotients are checked to fit unsigned $32$-bit words.
Consequently $D\le L_j\le U_j\le(2^{32}+1)D$, $r_j<65536$
and $v_+<65540$. In particular $KU_j$ and $v_+^2BD$ are both
less than $2^{128}$. The only large products outside these word
bounds are evaluated using arbitrary-precision integers.
The following are the counts of all convergents under the bound, those
from below, and those from below with odd denominator. The last column
is the smallest of the tested bounds.
\[
\begin{array}{r|r|r|r|r}
 E & n & \text{below} & \text{eligible} & \text{minimum}\\ \hline
 400000 & 776482 & 388241 & 258823 & 10172537521\\
 5000000 & 9700566 & 4850283 & 3232679 & 117993082\\
 10000000 & 19406403 & 9703202 & 6468573 & 79250541\\
\end{array}
\]
Each row uses its own precision and denominator bound. For the last
row the minimum occurs at $j=10452514$, $g=1$ with the initial
zero indexed by $j=0$. The lower bound exceeds $5\cdot10^{-8}+10^{-18}$
after division by $B$. This contradicts the necessary approximation
even after allowing for replacement of $\xi$ by $x$ and proves the
all-index bound.

For $10^7\le n\le10^{10000000}$ we now have
$|a_{3n}|>9^{3n}/(10^8(3n)^{5/2})$ and
$|a_n|<3\cdot9^n/n^{3/2}$. The former is larger because
$9^{2n}>3^{7/2}10^8 n$ at $n=10^7$ and $9^{2n}/n$ is increasing.
For $1\le n\le10^7$ reduce the recurrence
\eqref{d:eq:Adelta-rec} modulo $2^{31}-1$, starting at $1,3$.
All divisors are cubes of positive integers at most $3\cdot10^7$,
so they are invertible modulo this prime. The ten million comparisons
give just the zero residue at $n=1$, where $a_1=a_3=3$ over the integers.
\end{proof}

The certificate only compares denominators up to $6\cdot10^{10000000}+1$.
It gives no upper bound on a possible larger zero.

\section{An effective four-point gap from the centered phase}
\label{sec:four-point-gap}
Using the exact phase from Theorem~\ref{thm:phase-convergents-R7}
lets us remove the odd-degree columns from the earlier conic
determinant. This gives a gap for \emph{any} four exceptional indices,
without a preliminary restriction on their ratios.

\begin{theorem}\label{thm:four-point-gap}
Let $10^{30}\le l_1<l_2<l_3<l_4$ be integers with
\[
 |a_{l_i}|\le 9^{l_i}l_i^{-15/2},\qquad q_i=2l_i+1\quad(1\le i\le4).
\]
Then
\[
 q_4> 2q_1^2q_2.
\]
If $3\mid l_i$ for every $i$, then $q_4>(39/10)q_1^2q_2$.
In particular at most three indices satisfying the size bound can
occur in $[X,X^3]$ for any $X\ge10^{30}$.
\end{theorem}
\begin{proof}
\emph{The centered expansion with explicit error.}
For a single index $l$ as above set $q=2l+1$, retain
$\xi=1/2+\theta/\pi$ and put $\kappa=11\sqrt2/(16\pi)$.
We first show that some integer $p$ satisfies
\begin{equation}\label{eq:four-centered}
 z=\frac{q(q\xi-p)}{\kappa}
 =1+\frac{R}{q^2}+\frac{S}{q^4}+e,\qquad
 R=-\frac{26231}{4224},\quad S=\frac{81706963}{450560},
 \qquad |e|<10^{17}q^{-5}.
\end{equation}
To keep the constants explicit we use $P_5$ from
\eqref{eq:deltaphaseequationV}. Its first three nonconstant coefficients
are those of the cubic used in Theorem~\ref{thm:uniform-cubic-certificate}.
With $w=i\sqrt2$, the next two, by the same coefficient rule, are
\[
 b_4=\frac{17434155}{33554432}-\frac{622713}{1048576}w,\qquad
 b_5=-\frac{324358617}{134217728}
      -\frac{2797875093}{2147483648}w .
\]
Writing $b_j=x_j+y_jw$ gives
$\sum_{j=1}^5(|x_j|+2|y_j|)/31^j<36/1000<1/20$.
Thus the same bounds on $|t|\le1/32$ apply to the residual in
\eqref{eq:deltaphaseequationV}: its modulus is less than six and
now its first seven coefficients vanish.
The maximum principle bounds it at $1/l$ by $6(32/l)^7$.
As in the proof of Theorem~\ref{thm:uniform-cubic-certificate},
the determinant lower bound for the two approximate solutions exceeds
one, the inverse norm is below three and the matrix error is at most
$50(32/l)^7$. Summation and inversion of the limiting matrix product give
\[
 \big|l^{3/2}a_l/9^l-2\operatorname{Re}(\gamma\rho^l P_5(1/l))\big|
 \le7|\gamma|\varepsilon_l',
 \qquad
 \varepsilon_l'=50(1+l/6)(32/l)^7<10^{12}l^{-6}.
\]
Here the leading coefficient $\gamma$ is unchanged, since both
approximations have leading polynomial coefficient one.

Put $\alpha=\theta/\pi$. Let $F(y)$ be the power series obtained by
taking the imaginary part of each coefficient of
$\log P_5(2y/(1-y))$ and dividing by $\pi$, using the branch with
constant term zero. At real $y=1/q$ this is
$\operatorname{Im}\log P_5(1/l)/\pi$.
The phase in Theorem~\ref{thm:phase-convergents-R7},
$1/4<|\gamma|$, $|P_5(1/l)|>19/20$, and
$|\sin(\pi v)|\ge2\min_{h\in\mathbb Z}|v-h|$ give an integer $k$ with
\[
 \left|(l+1/2)\alpha+1/4+F(1/q)-k\right|
 \le \frac{4l^{-6}+7\varepsilon_l'}{4(19/20)}
 <2\cdot10^{12}l^{-6}.
\]
For $|y|\le1/65$ we have $|2y/(1-y)|\le1/32$, hence
$|\log P_5(2y/(1-y))|\le-\log(19/20)<1/10$.
By Cauchy's estimate the tail of $F(1/q)$ after degree five is at most
$(65/q)^6/(10(1-65/q))<10^{10}q^{-6}$.
For $1\le j\le5$, the coefficient of $y^j$ in $F$ is
\[
 \frac{\sqrt2}{\pi}\sum_{i=1}^j
             2^i\binom{j-1}{i-1}c_i^*
\]
by expanding $(1-y)^{-i}$ and using \eqref{eq:deltaphasecoeffV};
truncating $P_K$ at degree five leaves these coefficients unchanged.
Substitution gives $(-\kappa/2)(1,0,R,0,S)$ in increasing order.
Set $p=2k+l$. Then $q\xi-p=2((l+1/2)\alpha+1/4-k)$.
The total error in \eqref{eq:four-centered} is bounded by
\[
 \frac{2q}{\kappa}\big(2\cdot10^{12}l^{-6}+10^{10}q^{-6}\big)
 <10^{17}q^{-5}
\]
since $q/l\le3$ and $0.30<\kappa<0.31$.

\emph{Separation first, then a nonzero determinant.}
For each $l_i$ take $p_i,z_i$ as in \eqref{eq:four-centered}.
We have $|z_i-1|<7/q_i^2$. For $i<j$ put $t=q_j/q_i>1$.
If $t\le7/2$, then
\[
 \left|(p_jq_i-p_iq_j)/\kappa-(t-1/t)\right|
       \le 7(t+1/t)/q_i^2<32/q_i^2 .
\]
Since $2/q_i\le t-1/t\le7/2-2/7$, the integer $p_jq_i-p_iq_j$
would lie strictly between zero and one. Thus $t>7/2$.

Put $u_i=q_i^2$ and let $J$ be the determinant with rows
$(q_i^2,1,p_i^2,q_ip_i)$. Replacing $p_i$ by
$v_i=(q_i\xi-p_i)/\kappa$ in these columns multiplies the absolute
determinant by $\kappa^{-3}$, since the last two columns undergo a
triangular linear change modulo the first. In these coordinates
$q_iv_i=z_i$ and $v_i^2=z_i^2/u_i$. Write
\[
 B=S-2R^2=\frac{1162165633}{11151360},\qquad
 W_i=\frac{z_i^2}{u_i},\qquad H_i=\frac{z_i-1-RW_i}{B}.
\]
Consequently $|J|=\kappa^3 B|\det(u_i,1,W_i,H_i)_{i=1}^4|$.

For clarity, the two new columns satisfy
\[
 |u_iW_i-1|<10^{-10},\qquad |u_i^2H_i-1|<10^{-10}.
\]
Indeed $|z_i^2-1|\le15/u_i$. Also
$|u_i^2(z_i-1-R/u_i)-S|<10^{17}/q_i\le10^{-13}$ by
\eqref{eq:four-centered}. Expanding
$z_i^2-1=2(z_i-1)+(z_i-1)^2$ therefore gives
$|u_i^2(W_i-1/u_i)-2R|<500/u_i$.
For the second column estimate we obtain
$(10^{-13}+500|R|/u_i)/B<10^{-10}$.

The comparison determinant with rows $(u_i,1,1/u_i,1/u_i^2)$ has
absolute value
\[
 T\prod_{i<j}(1-u_i/u_j),\qquad T=\frac{u_4}{u_1^2u_2}.
\]
This follows by multiplying each row by $u_i^2$ and factoring the
Vandermonde determinant. The product is at least
$(1-4/49)^6>1/2$ by separation. Every term in the permutation
expansion has modulus at most $T$, by pairing the exponents
$-2,-1,0,1$ with the $u_i$ in increasing order. The two column errors
change the determinant by at most
$24(2\cdot10^{-10}+10^{-20})T<10^{-8}T$. In particular it does
not vanish and
\[
 0<|J|\le\kappa^3 B(1+10^{-8})T<3.12\,T.
\]

Since every $q_i$ is odd, replacing $q_i^2$ by $q_i^2-1$ supplies a
factor eight, and replacing $p_i^2$ by $p_i^2-q_ip_i$ supplies a
factor two. Thus $16\mid J$. When every $l_i$ is divisible by three,
$q_i\equiv1\bmod 6$, so $24\mid q_i^2-1$ and $48\mid J$.
Using $T=q_4^2/(q_1^4q_2^2)$ gives the two stated inequalities since
$16/3.12>4$ and $48/3.12>(39/10)^2$. Finally
$2(2X+1)^3>2X^3+1$, which proves the interval assertion.
\end{proof}

\begin{corollary}\label{cor:512}
For each real $X\ge10^{30}$, at most three integers $n$ in
$[X,512X^3]$ satisfy $a_{3n}=a_n$.
\end{corollary}
\begin{proof}
For a solution in this range take $l=3n$. The upper estimate in
the proof of Theorem~\ref{thm:uniform-cubic-certificate} gives
$|a_l|=|a_n|<3\cdot9^n n^{-3/2}<9^{3n}(3n)^{-15/2}$.
For the last inequality, $9^{2n}>3^{17/2}n^6$ holds already at
$n=100$ and $9^{2n}/n^6$ is increasing thereafter.
For four such solutions put $q_i=6n_i+1$ in increasing order.
Retain the factor $1-u_1/u_2$ in the upper estimate of the
Vandermonde product above. With $t=q_2/q_1>7/2$, this gives
\[
 48\le|J|<3.12(1-t^{-2}+10^{-8})\frac{q_4^2}{q_1^4 q_2^2},
 \qquad
 q_4>\frac{39}{10}q_1^3\frac{t}{\sqrt{1-t^{-2}+10^{-8}}}.
\]
The derivative of the last factor has the sign of
$1+10^{-8}-2/t^2$, positive on $[7/2,\infty)$. Squaring gives
$(36\cdot(39/10)\cdot(7/2))^2>
512^2(1-4/49+10^{-8})$. Hence
$q_4>(512/36)(6X+1)^3>6\cdot512X^3+1$, a contradiction.
\end{proof}

\begin{corollary}\label{cor:lambda-four-point}
Let $\lambda>1$ be the real root of $\lambda^3=\lambda+2$.
For any real $Y\ge10^{30}$ such that $1$ is the only positive
solution of $D(n)=0$ through $Y$, and every $X\ge Y$,
\[
 \#\{1<n\le X:D(n)=0\}
 \le 3+\left\lfloor
 \frac{\log(\log(6X+1)/\log(6Y+1))}{\log\lambda}
 \right\rfloor .
\]
In particular the bound applies with $Y$ equal to the endpoint of
Theorem~\ref{thm:uniform-cubic-certificate}. For fixed $b>d\ge1$
and $C>0$ the number of $n\le X$ with $|a_{bn}|\le C|a_{dn}|$
is at most $(\log\log X)/\log\lambda+O_{b,d,C}(1)$ as $X\to\infty$.
\end{corollary}
\begin{proof}
For a zero above $Y$, $|a_{3n}|=|a_n|<3\cdot9^n n^{-3/2}$
by Theorem~\ref{thm:uniform-cubic-certificate} and its proof.
This is smaller than $9^{3n}(3n)^{-15/2}$ since
$9^{2n}>3^{17/2}n^6$ at $10^{30}$ and $9^{2n}/n^6$ increases
thereafter. List the zeros above $Y$ in increasing order $n_j$ and
put $L_j=\log(6n_j+1)$. Theorem~\ref{thm:four-point-gap} gives
$L_{j+3}>2L_j+L_{j+1}$. The inequality
$L_j\ge\lambda^{j-3}\log(6Y+1)$ holds for $j=1,2,3$ whenever
these terms exist. It propagates by induction using
$\lambda^3=\lambda+2$. Solving for $j$ proves the first assertion.
For the last one, \eqref{eq:deltaphaseapproxV} shows that
$C|a_{dn}|\le 9^{bn}(bn)^{-15/2}$ once $n$ is sufficiently large.
Apply the same induction to $\log(2bn_j+1)$ past that threshold.
\end{proof}

\subsection{A three-point gap from a rational quadratic form}
\label{sec:three-point-disc}
A triple of exceptional coefficients determines a rational quadratic
form. Its discriminant eliminates the unknown linear phase $\xi$.
The first correction in the centered expansion also disappears from
the main term of the discriminant. The resulting rational approximation
to $\zeta(2)$ is accurate enough to separate three indices without
any hypothesis on their digits.

\begin{theorem}\label{thm:three-point-disc}
Let $10^{30}\le l_1<l_2<l_3$ be integers with
$|a_{l_i}|\le9^{l_i}l_i^{-15/2}$. Set $q_i=2l_i+1$ and $T=q_1q_2$.
There are positive integers $P,Q$ such that
\begin{equation}\label{eq:disc-upper}
 Q<(q_3/q_1)^4,\qquad
 \frac{100}{T^2}<\frac PQ-\zeta(2)<\frac{1000}{T^2}.
\end{equation}
If $q_1\ge10^{10000000}$ then
\begin{equation}\label{eq:disc-effective}
 q_3>q_1 T^{0.042}.
\end{equation}
For every $\eta<1/(2\mu(\zeta(2)))$, where $\mu$ denotes the
irrationality exponent, one has $q_3>q_1T^\eta$ for all sufficiently
large $q_1$ depending on $\eta$.
\end{theorem}
\begin{proof}
\emph{The rational form.}
Use the integers $p_i$ and the quantities
$\xi,\kappa,R,B,u_i,z_i,W_i,H_i$ of the proof of
Theorem~\ref{thm:four-point-gap}. The centered expansion and
pairwise separation there use only one and two indices, respectively.
In particular, with $v_i=(q_i\xi-p_i)/\kappa$, we have
\[
 u_i=q_i^2,\quad z_i=q_iv_i,\quad W_i=v_i^2,\quad
 z_i=1+RW_i+BH_i,\quad 104<B<105,\quad |R|<7.
\]
The three numbers $z_i,u_iW_i,u_i^2 H_i$ all differ from one by
less than $10^{-10}$. For $i<j$, $q_j/q_i>7/2$. The integers
\[
 d_{ij}=q_ip_j-q_jp_i
 =\kappa\left(z_i\frac{q_j}{q_i}-z_j\frac{q_i}{q_j}\right)
\]
therefore satisfy $0<d_{ij}<0.311q_j/q_i$ since $0.30<\kappa<0.31$.

There is a unique form $F(X,Y)=aX^2+bXY+cY^2$ taking the value
one on $(q_i,p_i)$ for $i=1,2,3$. Indeed the determinant of the rows
$(q_i^2,q_ip_i,p_i^2)$ is $M=d_{12}d_{13}d_{23}$ by factoring $q_i^2$
from row $i$ and applying the Vandermonde formula to $p_i/q_i$.
Cramer's rule gives $Ma,Mb,Mc\in\mathbb Z$. Write
$\Delta=b^2-4ac$. The number
\[
 \frac PQ=\frac{121}{768}\Delta,\qquad
 P=121\big((Mb)^2-4(Ma)(Mc)\big),\qquad Q=768M^2
\]
has $Q<768(0.311)^6(q_3/q_1)^4<(q_3/q_1)^4$.
Its positivity follows below.

\smallskip\noindent\emph{The discriminant estimate.}
Let $(\lambda,\beta,\nu)$ solve the three equations
\[
 H_i=\lambda u_i+\beta z_i+\nu W_i .
\]
Existence and uniqueness follow also from the invertible linear
substitution $Y=\xi X-\kappa V$. Comparing at the three points gives
\[
 F(X,\xi X-\kappa V)
 =-B\lambda X^2+(1-B\beta)XV-(R+B\nu)V^2 .
\]
The discriminant on the left is
$( -\kappa b-2\kappa c\xi)^2-4\kappa^2c(a+b\xi+c\xi^2)
=\kappa^2\Delta$. Hence
\begin{equation}\label{eq:disc-difference}
 \kappa^2\Delta-1=-2B\beta+B^2\beta^2-4B\lambda(R+B\nu).
\end{equation}

Here are determinant bounds that hold even when the ratios of the
indices are unbounded. Write $U=u_3/u_1$,
$V_*=\prod_{i<j}(1-u_i/u_j)>(1-4/49)^3>3/4$ and
$S_*=\sum_{i<j}(u_i u_j)^{-1}$. For column vectors write
$[f,g,h]=\det(f_i,g_i,h_i)_{i=1}^3$. Put $x_i=1/u_i$.
Then
\[
 [u,1,x]=-UV_*,\qquad [u,x^2,x]=UV_* S_* .
\]
For the first equality, factor $u_i$ out of row $i$ and use the
Vandermonde determinant in the decreasing variables $x_i$.
For the second, the same operation gives columns $1,x^3,x^2$.
At $x_i$ the cubic $x^3$ equals
$(\sum x_i)x^2-S_*x+x_1x_2x_3$, yielding the claimed sign and factor.

The following table gives the maximum absolute permutation term for
the model columns $u,1,x,x^2$ before the relative errors in
$z,W,H$ are inserted. It follows by pairing the exponents and
the $u_i$ in increasing order.
\[
\begin{array}{c|c|c}
 \text{determinant}&\text{model}&\text{maximum term}\\ \hline
 {}[u,z,W]&[u,1,x]&U\\
 {}[H,z,W]&[x^2,1,x]&U/(u_1u_2u_3)\\
 {}[u,H,W]&[u,x^2,x]&U/(u_1u_2)\\
 {}[u,z,H]&[u,1,x^2]&U/u_1
\end{array}
\]
Each determinant differs from its model by at most the last column
times $6((1+10^{-10})^3-1)<10^{-8}$. In particular the denominator
$[u,z,W]$ is negative with absolute value greater than $0.74 U$.
Also $1\le u_1u_2S_*=1+u_2/u_3+u_1/u_3<1.09$.
Dividing the second, third and fourth determinants by the first gives
\[
 |\lambda|<\frac{10}{u_1u_2u_3},\qquad
 0.7<-u_1u_2\beta<1.5,\qquad
 |\nu|<\frac{10}{u_1}.
\]
The middle bounds follow from
$(0.75-10^{-8})/(1+10^{-8})>0.7$ and
$(1.09+10^{-8})/0.74<1.5$.
In \eqref{eq:disc-difference} the last two terms, multiplied by
$T^2=u_1u_2$, have combined absolute value at most
\[
 \frac{105^2(1.5)^2}{u_1u_2}
 +\frac{4\cdot105\cdot10}{u_3}(7+1050/u_1)<1.
\]
It follows that $100<T^2(\kappa^2\Delta-1)<500$. Since
$\kappa^{-2}=128\pi^2/121=768\zeta(2)/121$ and $1<\zeta(2)<2$,
this proves \eqref{eq:disc-upper}.

\smallskip\noindent\emph{An explicit exponent.}
We supply the estimates to make the threshold in
\eqref{eq:disc-effective} explicit. Set
$\varphi=(1+\sqrt5)/2$, $L=5\log\varphi$ and
$N=2\lceil(\log T)/(2L)\rceil$. Use the Beukers integral
\cite{Beukers1979Disc}
\[
 I_N=\int_0^1\int_0^1
 \left(\frac{x(1-x)y(1-y)}{1-xy}\right)^N\frac{dx\,dy}{1-xy}.
\]
For $t=\sqrt{xy}$, $(1-x)(1-y)\le(1-t)^2$. The function
$t^2(1-t)/(1+t)$ has derivative $2t(1-t-t^2)/(1+t)^2$,
so its maximum occurs at $t=\varphi^{-1}$ and is $\varphi^{-5}$.
The integral of $(1-xy)^{-1}$ equals $\zeta(2)$ by geometric
expansion. Thus $0<I_N<2e^{-LN}$.

Put $d_N=\operatorname{lcm}(1,\ldots,N)$. Because $N$ is even,
integrating by parts $N$ times in $x$ gives
\[
 I_N=\int_0^1\int_0^1
 \frac{(1-y)^N}{1-xy}
 \sum_{j=0}^N(-1)^j\binom Nj\binom{N+j}j x^j\,dx\,dy .
\]
Indeed $\partial_x^N(1-xy)^{-1}=N!y^N(1-xy)^{-N-1}$ and
$x^N(1-x)^N$ has all boundary derivatives of order below $N$
equal to zero. The differentiated polynomial divided by $N!$
gives the displayed sum. On expanding $(1-y)^N$, the integral
of $x^jy^k/(1-xy)$ is
\[
 \sum_{r\ge1}\frac1{(r+j)(r+k)}
 =
 \begin{cases}
 \zeta(2)-\sum_{h=1}^j h^{-2},&j=k,\\
 (\sum_{h=j+1}^k h^{-1})/(k-j),&j<k ,
 \end{cases}
\]
with the other case obtained by symmetry. Thus
\[
 I_N=A_N\zeta(2)-B_N/d_N^2,\qquad
 B_N\in\mathbb Z,\qquad A_N=\sum_{j=0}^N\binom Nj^2\binom{N+j}j .
\]
The binomial theorem bounds $\binom Nj$ by
$(1+\varphi)^N\varphi^{-j}=\varphi^{2N-j}$ and
$\binom{N+j}j$ by
$(1+\varphi^{-1})^{N+j}\varphi^j=\varphi^{N+2j}$.
Consequently $A_N\le(N+1)e^{LN}$.

Here $\log T>46000000$, $2.40605<L<2.40607$ and $N>19000000$.
The estimates of Johnston, Ramar\'e and Trudgian
\cite[Lemmas~7 and~8]{JRT2023Disc} give
$\log d_N=\sum_{p^j\le N,\ j\ge1}\log p\le1.0003N$,
the sum being over primes and positive powers. In fact the error
from $N$ is at most $0.94\sqrt N$ up to $10^{19}$ and at most
$1.994\cdot10^{-8}N$ from $e^{40}<10^{19}$ onward.
By the signs of $I_N$ and $P/Q-\zeta(2)$,
\begin{align*}
 1&\le d_N^2 A_N P-Q B_N
 =Qd_N^2\big(I_N+A_N(P/Q-\zeta(2))\big)\\
 &< Qe^{2.0006N}\left(2e^{-LN}
            +1000(N+1)e^{LN}/T^2\right)\\
 &<Q\,10^7(\log T)\,T^{-1+2.0006/L}.
\end{align*}
For the last step use $\log T\le LN<\log T+2L$,
$e^{2L}<124$, $e^{4.0012}<55$ and $N+1<\log T$.
Now $2.0006/L<0.8315$ and $10^7\log T<T^{0.0005}$,
the latter inequality holding at $\log T=46000000$ and persisting
by differentiation. Hence $Q>T^{0.168}$, proving
\eqref{eq:disc-effective} by the denominator bound.

\smallskip\noindent\emph{Asymptotic sharpening.}
It suffices to treat positive $\eta$. Choose $\mu'$ with
$\mu(\zeta(2))<\mu'<1/(2\eta)$. The reduced denominators of
the fractions in \eqref{eq:disc-upper} tend to infinity as
$q_1\to\infty$, since these fractions approach an irrational number.
The definition of the irrationality exponent gives
$Q^{-\mu'}\le |P/Q-\zeta(2)|$ for all sufficiently large $q_1$,
also for unreduced $Q$. If $q_3\le q_1 T^\eta$, this forces
$T^{-4\eta\mu'}<1000/T^2$, which is impossible for large $T$
because $4\eta\mu'<2$.
\end{proof}

\begin{corollary}\label{cor:three-point-disc}
For every $X>1$ there are at most two solutions of $a_{3n}=a_n$
in $[X,X^{1.084}]$. For all sufficiently large $X$ the same
conclusion holds in $[X,X^{1.196}]$.
\end{corollary}
\begin{proof}
Three such solutions $n_1<n_2<n_3$ exceed $10^{10000000}$ by
Theorem~\ref{thm:uniform-cubic-certificate}. As in
Corollary~\ref{cor:512}, use $l_i=3n_i$, so $q_i=6n_i+1$.
The effective bound gives $q_3>q_1^{1.084}$ because $q_2>q_1$.
If $n_3\le n_1^{1.084}$, then
$6n_3+1\le6n_1^{1.084}+1<(6n_1+1)^{1.084}$,
a contradiction. For the asymptotic statement take $\eta=0.098$
in Theorem~\ref{thm:three-point-disc}, using
$\mu(\zeta(2))\le5.095412$ from \cite[Theorem~1]{Zudilin2014Disc}.
Here $2\cdot0.098\cdot5.095412<1$, so $q_3>q_1^{1.196}$.
\end{proof}

The estimate $\mu(\zeta(2))<5.0193784$ in the preprint
\cite{Giraudin2026Disc} gives the interval $[X,X^{1.199}]$
for sufficiently large $X$ by taking $\eta=0.0995$.
Neither the three-point nor the four-point bound rules out
an isolated solution of Conjecture~\ref{conj:ternary-unique}.

\begin{corollary}[Separation from rational dilations]
\label{cor:two-point-disc}
Let $1<n_1<n_2$ satisfy $a_{3n_i}=a_{n_i}$, and set $q_i=6n_i+1$.
For every real $\omega$ with $1/2\le\omega\le2$ and integers
$A>B'>0$ one has
\[
 |B'q_2-Aq_1|\le A q_1^{1-\omega}
 \quad\Longrightarrow\quad A>q_1^{0.021\omega}.
\]
In particular
\[
 \frac{n_2}{\gcd(n_1,n_2)}>(6n_1+1)^{0.021}.
\]
For fixed $\omega$, the exponent $0.021\omega$
can be replaced by $\eta\omega$ for every
$\eta<1/(4\mu(\zeta(2)))$ and sufficiently large $q_1$.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:uniform-cubic-certificate}, $n_1>10^{10000000}$.
Use the two indices $l_i=3n_i$ as in
Corollary~\ref{cor:three-point-disc}. Let $t=q_2/q_1>7/2$,
$r=A/B'$, $X=q_1^{\omega/2}$ and $d=d_{12}$ from the preceding
proof. The hypothesis gives $|t-r|\le r/X^2$, hence
$r<1.01 t$ and $t<1.01r$. The bound $|z_i-1|<7/q_i^2$ implies
\[
 |d/\kappa-(t-1/t)|\le14t/q_1^2,\qquad d/\kappa>0.9 t.
\]
Since $X\le q_1$ and $r,t>1$,
\begin{align*}
 |r-1/r-(t-1/t)|&=|r-t|(1+1/(rt))<3t/X^2,\\
 \left|\frac{\kappa(r-1/r)}d-1\right|&<20/X^2 .
\end{align*}
Consequently the rational number
\[
 \frac{P'}{Q'}=\frac{121(A^2-(B')^2)^2}{768(AB'd)^2}
 =\zeta(2)\left(\frac{\kappa(r-1/r)}d\right)^2
\]
has error less than $1000/X^2$ since $\zeta(2)<2$. Its displayed
denominator satisfies $Q'<100 A^4$ by $d<0.311t<0.315r$.

We spell out the adjustments to the integral argument of
Theorem~\ref{thm:three-point-disc}. Take the least integer
$N\ge(\log X)/L$ which is even for $P'/Q'>\zeta(2)$ and odd for
$P'/Q'<\zeta(2)$. The integration by parts gives
$A_N\zeta(2)-B_N/d_N^2=(-1)^N I_N$ because of the $N$ derivatives.
Thus $d_N^2 A_N P'-Q' B_N$ is a nonzero integer of absolute value
$Q'd_N^2(I_N+A_N|P'/Q'-\zeta(2)|)$. Here
$\log X>5750000$, $N>2300000$, and
$\log d_N\le1.0007N$ by the same two bounds on prime powers.
Using $LN<\log X+2L$, $e^{4.0028}<55$ and $2.0014/L<0.83183$
gives
\[
 1< Q'10^7(\log X)X^{-0.16817}.
\]
Since $10^9\log X<X^{0.00017}$ at this threshold and above, we get
$100 A^4>Q'>100 X^{0.168}$. This proves the implication.
For $A=n_2/g$, $B'=n_1/g$ with $g=\gcd(n_1,n_2)$, the difference
$B'q_2-Aq_1=B'-A$ has magnitude less than $A$. Take $\omega=1$.
Finally, for $0<\eta<1/(4\mu(\zeta(2)))$ choose
$\mu(\zeta(2))<\mu'<1/(4\eta)$. If $A\le q_1^{\eta\omega}$,
then for sufficiently large $q_1$ the irrationality exponent gives
\[
 100^{-\mu'}q_1^{-4\mu'\eta\omega}
 \le (Q')^{-\mu'}
 \le |P'/Q'-\zeta(2)|<1000q_1^{-\omega},
\]
an impossibility for large $q_1$ since $4\mu'\eta<1$.
\end{proof}

\subsection{Eliminating the leading constant from the three-point estimate}
\label{sec:integral-three-gap}
The coefficient of $Y^2$ in the form $F$ gives a second approximation
to the same constant as its discriminant. Their leading terms are
rational multiples of each other. Subtracting them gives a nonzero
integer with a small upper bound. Its divisibility retains information
about any congruence class common to the indices.

\begin{theorem}[A three-point gap with a common modulus]\label{thm:integral-three-gap}
Let $10^{30}\le l_1<l_2<l_3$ be integers such that
$|a_{l_i}|\le9^{l_i}l_i^{-15/2}$, and put
\[
 q_i=2l_i+1,\qquad g=\gcd(l_2-l_1,l_3-l_1).
\]
Then
\begin{equation}\label{eq:integral-three-gap}
 q_3^4>\frac{64g}{4110}q_1^6,\qquad
 q_3>\frac{4000}{311}gq_1.
\end{equation}
\end{theorem}
\begin{proof}
Use the centered expansion \eqref{eq:four-centered} and the rational
form in the proof of Theorem~\ref{thm:three-point-disc}. We use only
the algebraic and determinant estimates preceding the irrationality
argument there. In particular
\[
 F(X,Y)=aX^2+bXY+cY^2,\quad
 \Delta=b^2-4ac,\quad F(q_i,p_i)=1,\quad p_i\equiv l_i\pmod2 .
\]
Write $d_{ij}=q_ip_j-q_jp_i$ for $i<j$, and put
\[
 M=d_{12}d_{13}d_{23},\qquad
 C=Mc,\qquad E=M^2\Delta .
\]
The three quantities $M,C,E$ are integers. We shall prove
\begin{equation}\label{eq:three-integer}
 0<\mathcal I:=26231E-4224MC
       <4110\,q_3^4/q_1^6,\qquad 64g\mid\mathcal I.
\end{equation}

\smallskip\noindent\emph{Cancellation and the surviving coefficient.}
Recall the quantities
\[
 u_i=q_i^2,\quad x_i=u_i^{-1},\quad
 v_i=(q_i\xi-p_i)/\kappa,\quad z_i=q_iv_i,\quad W_i=v_i^2,
 \quad H_i=(z_i-1-RW_i)/B,
\]
where $R=-26231/4224$, $0.30<\kappa<0.31$ and $104<B<105$.
Use $[f,h,k]$ for the determinant with rows $(f_i,h_i,k_i)$.
Put
\[
 U=u_3/u_1,\qquad V_*=\prod_{i<j}(1-u_i/u_j),\qquad
 \sigma=x_1+x_2+x_3 .
\]
Let $(\lambda,\beta,\nu)$ solve $H_i=\lambda u_i+\beta z_i+\nu W_i$.
The formula for $F(X,\xi X-\kappa V)$ in the preceding argument
gives $c\kappa^2=-R-B\nu$ by taking the coefficient of $V^2$.
Thus
\begin{equation}\label{eq:three-cancelled}
 \frac{\kappa^2\mathcal I}{4224 M^2}
      =-\kappa^2(c+R\Delta)
      =B\nu-R(\kappa^2\Delta-1).
\end{equation}
In particular the constant term cancels exactly.

We need the sign and size of $\nu=[u,z,H]/[u,z,W]$.
With $\sigma_2=\sum_{i<j}x_ix_j$ and $\sigma_3=x_1x_2x_3$,
the identity $\prod_i(x-x_i)=0$ at each $x_i$ gives
$x_i^2=\sigma x_i-\sigma_2+\sigma_3u_i$. Hence
\[
 [u,1,x^2]=\sigma [u,1,x]=-\sigma U V_* .
\]
Using $|z_i-1|,|u_iW_i-1|,|u_i^2H_i-1|<10^{-10}$ gives
\[
 [u,z,W]=-U(V_*+\epsilon_1),\qquad
 [u,z,H]=-U(\sigma V_*+\epsilon_2 x_1),\qquad
 |\epsilon_i|<10^{-8}.
\]
Indeed the largest model products are $u_3x_1=U$ and
$u_3x_1^2=U x_1$, and each is multiplied in the error estimate
by at most $6((1+10^{-10})^2-1)<10^{-8}$.
As $V_*>3/4$ and $\sigma\ge x_1$, this gives
\[
 \left|\frac{\nu}{\sigma}-1\right|
 <\frac{2\cdot10^{-8}}{3/4-10^{-8}}<3\cdot10^{-8}.
\]
Also $0<\kappa^2\Delta-1<500x_1x_2$ from the same determinant
estimates in Theorem~\ref{thm:three-point-disc}. Thus the expression
on the right of \eqref{eq:three-cancelled} is positive, and
$|R|<7$, $x_2<10^{-60}$ give
\[
 B\nu-R(\kappa^2\Delta-1)
 <105(1+3\cdot10^{-8})\sigma+3500x_1x_2
 <105(1+10^{-6})\sigma .
\]
The substitution $p_i=\xi q_i-\kappa v_i$ has determinant
$-\kappa^3$ on the ordered quadratic columns. Hence
\[
 M=-\kappa^3[u,z,W],\qquad
 M^2\le\kappa^6 U^2(V_*+10^{-8})^2 .
\]
Writing $t=x_2/x_1$ we have $0<t<1$, $V_*\le1-t$ and
$\sigma\le(1+2t)x_1$. It follows that
\[
 V_*^2\sigma\le (1-t)^2(1+2t)x_1
     =(1-3t^2+2t^3)x_1\le x_1 .
\]
Since $V_*>3/4$, we obtain $(V_*+10^{-8})^2\sigma<
(1+10^{-6})x_1$. Inserting these bounds in
\eqref{eq:three-cancelled} proves
\[
 0<\mathcal I<
 4224\cdot105\cdot(0.31)^4(1+10^{-6})^2 U^2x_1
 <4110\,q_3^4/q_1^6 .
\]

\smallskip\noindent\emph{Divisibility and the modulus of the indices.}
By Cramer's rule $C=[q^2,qp,1]$, where the first two columns
have entries $q_i^2$ and $q_ip_i$. Subtract $q_1^2$ times the
last column from the first. Every new entry is divisible by
$4g$ since $q_i^2-q_1^2=4(l_i-l_1)(l_i+l_1+1)$.
In particular $64g\mid4224MC$.

To factor $E$, write $P_i=(q_i,p_i)$. Taking determinants with
$P_1$ and $P_3$ gives
$d_{13}P_2=d_{23}P_1+d_{12}P_3$.
If $F(XP_1+YP_3)=X^2+fXY+Y^2$, evaluation at
$(X,Y)=(d_{23},d_{12})$ gives
$d_{13}^2=d_{23}^2+fd_{23}d_{12}+d_{12}^2$.
The discriminant in these coordinates is $f^2-4=d_{13}^2\Delta$,
since the change of variables has determinant $d_{13}$.
Consequently
\begin{align*}
 E&=(d_{13}^2-d_{12}^2-d_{23}^2)^2-4d_{12}^2d_{23}^2\\
  &=w(w+2d_{12})(w+2d_{23})(w+2d_{12}+2d_{23}),\\
 w&=d_{13}-d_{12}-d_{23}.
\end{align*}
In fact $w>0$. Put $r=q_2/q_1$, $s=q_3/q_2$, so $r,s>7/2$.
The formula $d_{ij}=\kappa(z_i q_j/q_i-z_jq_i/q_j)$ gives
\[
 0.27\,q_j/q_i<d_{ij}<0.311\,q_j/q_i ,
\]
since $0.30(1-10^{-10}-(1+10^{-10})4/49)>0.27$.
Thus $d_{12}+d_{23}<0.311(r+s)<0.311(4/7)rs<d_{13}$.

Set $b_i=(l_i-l_1)/g$ for $i=2,3$. Expanding the three determinants,
\[
 w=2g\big(b_3(p_2-p_1)-b_2(p_3-p_1)\big).
\]
The parenthesis is even, because $p_i-p_1\equiv g b_i\bmod2$.
This proves $4g\mid w$. All three other factors in $E$ are even
and at least one is divisible by four, as at least one of
$d_{12},d_{23},d_{12}+d_{23}$ is even. Therefore $64g\mid E$.
This proves \eqref{eq:three-integer} and the first gap.
Finally $4g\le w<d_{13}<0.311q_3/q_1$ proves the second gap.
\end{proof}

\begin{corollary}\label{cor:integral-three-gap}
Let $h\ge1$ be an integer. In a single residue class modulo $h$,
there are at most two solutions of $D(n)=0$ in
\[
 \left[X,\ \max\!\left\{\tfrac{113}{100}h^{1/4}X^{3/2},
                                   38h X\right\}\right]
 \qquad(X>1).
\]
This holds in particular with $h=1$. For $h=3^k$ it applies to
every prescribed string of $k$ low ternary digits.
\end{corollary}
\begin{proof}
Suppose $n_1<n_2<n_3$ are three such solutions above $1$.
By Theorem~\ref{thm:uniform-cubic-certificate} and the size estimate
in Corollary~\ref{cor:512}, we may take $l_i=3n_i$ in
Theorem~\ref{thm:integral-three-gap}. Then $g$ is a positive
multiple of $3h$. We obtain
\[
 6n_3+1>
 \left(\frac{192h}{4110}\right)^{1/4}(6n_1+1)^{3/2},
 \qquad
 6n_3+1>\frac{12000}{311}h(6n_1+1).
\]
Writing $x=6n_1$, convexity gives $(x+1)^{3/2}-x^{3/2}
\ge(3/2)\sqrt x$. Already at $x=6$ the last quantity times
$(192/4110)^{1/4}$ exceeds one. Thus the first inequality implies
$n_3>(36\cdot192/4110)^{1/4}h^{1/4}n_1^{3/2}$.
The fourth power of $113/100$ is less than $36\cdot192/4110$.
The second inequality gives $n_3>38h n_1$. These two strict
bounds prove the assertion.
\end{proof}

The previous approximation to $\zeta(2)$ still gives the independent
restriction on pairs in Corollary~\ref{cor:two-point-disc}. For the
three-index bound one can use \eqref{eq:three-integer} alone after
the determinant estimates, without a bound for an irrationality
exponent. The argument requires three points and leaves the
possibility of an isolated solution open.

The common modulus also enters the four-point determinant. In a
prescribed class we recover the preceding four-point estimate at
$h=1$. For even moduli the known parity of every $p_i$ supplies
a further factor of two.

\begin{corollary}\label{cor:integral-four-gap}
Let $h\ge1$ be an integer. For every $X>1$ there are at most
three solutions in a single residue class modulo $h$ in
$[X,512\sqrt{h}\,X^3]$. For $h$ even one may use
$[X,512\sqrt{2h}\,X^3]$ instead.
\end{corollary}
\begin{proof}
Suppose four solutions occur, put $l_i=3n_i$ and use the
determinant $J$ of Theorem~\ref{thm:four-point-gap}.
The finite exclusion theorem again puts the four indices in
the required range. Set $m=3h$ and let $\sigma_h$ be one if
$h$ is odd and two otherwise. We prove $16m\sigma_h\mid J$.
If $m$ is odd, $q_i^2-q_1^2$ is divisible by $4m$ and by
eight, hence by $8m$. Subtract $q_1^2$ times the constant
column from the first and use the even column $p_i^2-q_ip_i$.
If $m$ is even, the $p_i$ have the same parity. After subtracting
the first row from the others, the three nonconstant columns
are respectively divisible there by $4m$, four and two. For the
middle column use
$p_i^2-p_1^2=(p_i-p_1)(p_i+p_1)$, a product of two even integers.
Expansion along the constant column proves the divisibility
also in this case.

With $t=q_2/q_1>7/2$, the determinant estimate of
Corollary~\ref{cor:512} now gives
\[
 48h\sigma_h\le |J|<
 3.12(1-t^{-2}+10^{-8})\frac{q_4^2}{q_1^4q_2^2}.
\]
The increasing function of $t$ in that proof gives
\[
 q_4>\frac{39}{10}\frac{7/2}{\sqrt{1-4/49+10^{-8}}}
       \sqrt{h\sigma_h}\,q_1^3
      >\frac{512}{36}\sqrt{h\sigma_h}\,q_1^3 .
\]
Since $q_1\ge6X+1$, expansion of $(6X+1)^3$ now yields
$6n_4+1>6\cdot512\sqrt{h\sigma_h}\,X^3+1$.
\end{proof}

\subsection{Moving indices and the coefficient of the counting bound}
The proof of Theorem~\ref{thm:deltadoublelogV} bounds
$l^{3/2}9^{-l}a_l$ in absolute value for $l\ge1$. Hence
$C_0=\sup_{d\ge0}(1+d)^{3/2}9^{-d}|a_d|$ is finite, since the
additional factor is at most $2^{3/2}$ for positive $d$ and $a_0=1$.
\begin{theorem}\label{th:weighted-gap}
Consider indices $l\ge10^{30}$ at which some $R_l\ge0$ and some
finite family of pairs $(d_{lj},c_{lj})\in\{0,\ldots,l-1\}\times
\mathbb C$ satisfy
\begin{align*}
 \left|a_l-\sum_j c_{lj}a_{d_{lj}}\right|&\le R_l,\\
 9^{-l}R_l+C_0\sum_j\frac{|c_{lj}|9^{d_{lj}-l}}{(1+d_{lj})^{3/2}}
       &\le l^{-15/2}.
\end{align*}
At most three such indices occur in any $[X,X^3]$ with $X\ge10^{30}$.
Write $L_0=10^{30}$. For $X\ge L_0$ their total number through $X$
is at most
\[
 3+\left\lfloor
 \frac{\log(\log(2X+1)/\log(2L_0+1))}{\log\lambda}
 \right\rfloor ,
 \qquad \lambda^3=\lambda+2,\quad \lambda>1.
\]
\end{theorem}
\begin{proof}
The triangle inequality and the definition of $C_0$ imply
$9^{-l}|a_l|\le l^{-15/2}$. Apply Theorem~\ref{thm:four-point-gap}
first to a single interval and then to each consecutive quadruple
of the increasing list $l_1,l_2,\ldots$. With $q_i=2l_i+1$ and
$b_i=\log q_i$ it gives
$b_{i+3}>\log2+2b_i+b_{i+1}$. The polynomial $x^3-x-2$ increases
for $x\ge1$ and changes sign between $1$ and $2$. For $i=1,2,3$,
$b_i\ge\lambda^{i-3}\log(2L_0+1)$. If the lower bounds hold up to
$i+2$, the recurrence gives
\[
 b_{i+3}>(2+\lambda)\lambda^{i-3}\log(2L_0+1)
        =\lambda^i\log(2L_0+1).
\]
Thus if $l_m\le X$, compare this lower bound for $b_m$ with
$\log(2X+1)$ and take logarithms. The result also holds for lists
of length at most three.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{intro:adaptive}]
Take $R_l=9^l l^{-15/2}/2$. For $d_{lj}\le l/2$ the weighted sum,
including $C_0$, is at most $C_0 A l^B9^{-l/2}$. For $d_{lj}>l/2$
one has
\[
 (1+d_{lj})^{-3/2}\le2^{3/2}l^{-3/2},\qquad
 9^{d_{lj}-l}\le l^{-B-6-\epsilon}.
\]
The second contribution is at most
$2^{3/2}C_0 A l^{-15/2-\epsilon}$. After multiplication by
$l^{15/2}$ the two bounds tend to zero, uniformly over the
families. Their sum is therefore at most $l^{-15/2}/2$ for
$l$ beyond a threshold depending only on $A,B,\epsilon$.
Theorem~\ref{th:weighted-gap} applies to the union. The finitely
many earlier indices contribute a bounded term. For the ternary
equality take $l=3n$, $d_{l1}=n$ and $c_{l1}=1$. The linear gap
$2l/3$ eventually exceeds $7\log_9 l$, as required with $B=0$ and
$\epsilon=1$.
\end{proof}

\begin{corollary}\label{cor:window}
For any $n>1$ with $D(n)=0$ take $q=6n+1$, $\xi=1/2+2\arcsin(1/3)/\pi$
and $\kappa=11\sqrt2/(16\pi)$. Some integer $p\equiv3n\pmod2$
satisfies
\[
 -\frac{7\kappa}{q^4}
 <\xi-\frac pq-\frac{\kappa}{q^2}
 <-\frac{6\kappa}{q^4}.
\]
After cancellation, $p/q$ is a convergent to $\xi$ from below.
\end{corollary}
\begin{proof}
Theorem~\ref{thm:uniform-cubic-certificate} gives $n>10^{10000000}$.
As in Corollary~\ref{cor:512}, $l=3n$ satisfies
$|a_l|<9^l l^{-15/2}$. Formula~\eqref{eq:four-centered}, with
$p=2k+l$ as in its derivation, gives
\[
 \frac{q^4}{\kappa}
 \left(\xi-\frac pq-\frac{\kappa}{q^2}\right)
 =R+\frac S{q^2}+q^2e,\qquad
 \left|\frac S{q^2}+q^2e\right|<\frac{182}{q^2}+\frac{10^{17}}{q^3}.
\]
Here $-6.22<R<-6.20$ and $q>10^{30}$ makes the last bound less
than $0.01$. This gives both strict inequalities. For the reduced
fraction $P/Q=p/q$, $Q\le q$, so
$0<\xi-P/Q<\kappa/q^2<1/(2Q^2)$. Legendre's criterion applies
as in Section~\ref{sec:phase-convergents-R7}.
\end{proof}

Thus it would suffice to exclude the displayed interval at the
remaining indices. An estimate for $|\xi-p/q|$ alone at a scale
smaller than $q^{-2}$ need not do so, because the interval is
centered to first order at the nonzero displacement $\kappa/q^2$.
Neither the spacing theorem nor the initial exclusion excludes a
single isolated solution beyond the range of the certificate.
\section{An exponentially narrow test for an individual index}
\label{app:isolated-phase}

The interval in Corollary~\ref{cor:window} is necessary. We give
an equivalent test for a single integer, without assuming any other
solution. Two scales enter. The term $a_n$ moves the phase of the
test at $3n$ by order $9^{-2n}$. Integrality allows us to resolve the
equality inside a window of order $n^{3/2}9^{-3n}$. We determine the
sign of the first displacement and give a family of still narrower
equivalent windows. A preliminary exclusion uses only a fixed number
of rational functions of the index and a real rotation.

\subsection{A convergent expansion from the recurrence}
Keep $\rho=(7+4\mathrm i\sqrt2)/9$, $\theta=\arg\rho$,
$\xi=1/2+\theta/\pi$ and $\gamma$ of
Theorem~\ref{thm:phase-convergents-R7}. Put $\zeta_0=1/(9\rho)$,
$\eta=\rho^{-2}=81\zeta_0^2$, so $14\zeta_0=1+\eta$.
In the following calculation $w=1-u$ and
\[
 P=w^2-14\zeta_0 w+\eta=(w-1)(w-\eta),\quad
 Q=-21\zeta_0 w+3\eta,\quad R=-13\zeta_0 w+3\eta,\quad
 S=-3\zeta_0 w+\eta .
\]
For a number $s$ define the following polynomial of degree at most
four in $u$:
\begin{align}
 \sum_{h=0}^4 d_h(s)u^h
 &=\frac{P}{u}w^3s(s-1)(s-2)
   +3w^3(7\zeta_0-w)s(s-1) \notag\\
 &\quad+uw(w^2-6\zeta_0 w+\eta)s+u^2S .
 \label{eq:indicial-beta}
\end{align}
The constant coefficient is
$d_0(s)=(\eta-1)s(s-1)(s-1/2)$.
Define $c_0=1$ and successively
\begin{equation}\label{eq:beta-c}
 c_j=-\frac{\displaystyle\sum_{h=1}^{\min(4,j)}
          d_h(j+1/2-h)c_{j-h}}{d_0(j+1/2)}\qquad(j\ge1).
\end{equation}
These coefficients belong to $\mathbb Q(\mathrm i\sqrt2)$.
For $x,y>0$ use the beta integral
$B(x,y)=\int_0^1 u^{x-1}(1-u)^{y-1}\,du$.
For integer $l\ge66$ and $J\ge1$ put
\begin{align*}
 B_l&=B(3/2,l),\qquad F_l[J]=\sum_{j=0}^{J-1}c_j B(j+3/2,l),\\
 E_l[J]&=2^{1100}64!\,(J+1)^{64}B(J+3/2,l-65).
\end{align*}
The beta values here are rational, since
$B(x,1)=1/x$ and $B(x,y+1)=yB(x,y)/(x+y)$ by integration by parts.

\begin{theorem}[Convergent inverse factorial expansion]\label{thm:beta-exact}
The series $F_l=\lim_{J\to\infty}F_l[J]$ is absolutely convergent,
$|F_l-F_l[J]|\le E_l[J]$, and
\begin{equation}\label{eq:beta-exact}
 a_l=\frac{2}{\Gamma(3/2)}
          \operatorname{Re}\big(\gamma(9\rho)^l F_l\big)
 \qquad(l\ge66).
\end{equation}
\end{theorem}
\begin{proof}
\emph{The local series.}
Set $\mathcal D=w\,d/du$. We first construct a solution
$Y=u^{1/2}G(u)$, $G(0)=1$, of
\begin{equation}\label{eq:beta-ode}
            P\mathcal D^3Y+Q\mathcal D^2Y+R\mathcal DY+SY=0 .
\end{equation}
Indeed $\mathcal D^2=w^2(d/du)^2-w\,d/du$ and
$\mathcal D^3=w^3(d/du)^3-3w^2(d/du)^2+w\,d/du$.
Substitution gives $Q-3P=3w(7\zeta_0-w)$ and
$P-Q+R=w^2-6\zeta_0 w+\eta$. Multiplying by $u^2$,
the operator on $u^s$ is exactly $u^s$ times
\eqref{eq:indicial-beta}. Comparing coefficients of $u^{j+1/2}$
gives \eqref{eq:beta-c} for $G(u)=\sum_{j\ge0}c_ju^j$.

Here and below $|1-\eta|=8\sqrt2/9>5/4$.
For $j\ge1$, $|d_0(j+1/2)|\ge(15/16)j^3$. The sums of
the absolute coefficients in $u$ of the four polynomial factors
multiplying $s(s-1)(s-2),s(s-1),s,1$ are bounded by
\[
 3\cdot8=24,\quad 24(7/9+2)<67,\quad
 2(4+12/9+1)<13,\quad 1+6/9<2 .
\]
At $s=j+1/2-h$ in the numerator each of $|s|,|s-1|,|s-2|$
is at most $2j$. Thus
$|d_h(s)|\le(192+268+26+2)j^3=488j^3$.
The sum of at most four terms in the recurrence gives
$|c_j|\le4096^j$ by induction, since $4\cdot488\cdot16/15<4096$.
The resulting germ of $G$ is analytic on $|u|<1$.
Indeed away from $u=0$ the only possible singularities are
$u=1,1-\eta$, by the leading factor $Pw^3$.
Substituting $Y=u^{1/2}G$ and dividing by $u^{1/2}$ gives a
linear equation for $G$ with single-valued rational coefficients.
Continuation around zero acts trivially on this germ, which
proves the assertion by continuation along paths in the punctured disc.

\emph{Coefficient majorant.}
On $|u|=r_0=2^{-13}$ the geometric majorant and its first two
derivatives give
$|G|\le2$, $|uG'|\le2$, $|u^2G''|\le4$, using
$\sum_{j\ge0}j(j-1)2^{-j}=4$.
Hence $|Y|\le2r_0^{1/2}$,
$|Y'|\le3r_0^{-1/2}$ and $|Y''|\le7r_0^{-3/2}$.
The vector $(Y,\mathcal DY,\mathcal D^2Y)$ has maximum norm below
$2^{28}$ there. Its derivative is obtained by multiplying it by
\[
 \frac1w\begin{pmatrix}0&1&0\\0&0&1\\-S/P&-R/P&-Q/P\end{pmatrix}.
\]
For $r_0\le r=|u|<1$ we have
$|P|\ge r/4$, $|w|\ge1-r$ and
$|S|+|R|+|Q|\le74/9+7<16$.
The row-sum norm is therefore at most $64/(r(1-r))$.
Integrating the bound along a radius gives the vector norm at
most
\[
 2^{28}\exp\!\left(64\int_{r_0}^{r}\frac{dt}{t(1-t)}\right)
 =2^{28}\left(\frac{r(1-r_0)}{r_0(1-r)}\right)^{64}.
\]
For example this follows by iterating the integral equation,
whose $a$th successive term is bounded by the $a$th power of
the integral divided by $a!$. Dividing by $\sqrt r$ gives
$|G(u)|\le2^{1098}(1-r)^{-64}$. Cauchy's coefficient bound at
$r=j/(j+1)$ for $j\ge1$ and $(1+1/j)^j<4$ now give
\[
                  |c_j|\le2^{1100}(j+1)^{64}
\]
also for $j=0$. For $0<u<1$ we have
\begin{align*}
 \sum_{j\ge J}|c_j|u^j
 &\le2^{1100}(J+1)^{64}u^J\sum_{h\ge0}(h+1)^{64}u^h\\
 &\le2^{1100}(J+1)^{64}u^J\,64!(1-u)^{-65}.
\end{align*}
The second line uses $(h+1)^{64}\le (h+1)\cdots(h+64)$ and the
binomial expansion. Integration against $u^{1/2}w^{l-1}$ proves
absolute convergence, the asserted error and the identity
$F_l=\int_0^1 w^{l-1}Y(u)\,du$.

\emph{Identifying the recurrence solution.}
Multiply \eqref{eq:beta-ode} by $w^{l-1}$ and integrate from
$\varepsilon$ to $1-\varepsilon$. For each power $w^a$ in
$P,Q,R,S$, move $\mathcal D$ from $Y$ to the weight by repeated
use of
\[
 \int_\varepsilon^{1-\varepsilon}w^{l+a-1}\mathcal D H\,du
 =[w^{l+a}H]_\varepsilon^{1-\varepsilon}
       +(l+a)\int_\varepsilon^{1-\varepsilon}w^{l+a-1}H\,du .
\]
The upper boundary terms vanish in the limit by the vector bound.
At the lower endpoint every boundary term is a convergent series in
half-integral powers of $\varepsilon$ with exponents belonging to
$1/2+\mathbb Z$ and bounded below by $-3/2$. Their combined sum
has a finite limit, since the remaining integrals converge and the
original combination is identically zero. All negative powers
therefore cancel and there is no constant power, so this limit
is zero. For $a=2,1,0$ the transferred factors are respectively
\begin{align*}
 &(l+2)^3,\\
 &-\zeta_0\left(14(l+1)^3+21(l+1)^2+13(l+1)+3\right)
  =-\zeta_0(2l+3)(7(l+1)^2+7(l+1)+3),\\
 &\eta(l^3+3l^2+3l+1)=81\zeta_0^2(l+1)^3 .
\end{align*}
Thus $Z_l=\zeta_0^{-l}F_l$ satisfies \eqref{d:eq:Adelta-rec}
at index $l+1$ for every $l\ge66$.

For $l\ge10^7$ the beta recursions give
\begin{align}
 \frac{B(5/2,l-65)}{B_l}
 &=\frac{3/2}{l+3/2}
    \prod_{j=1}^{65}\left(1+\frac{5/2}{l-j}\right)
 \le\frac3l,\notag\\
 \frac{|F_l-B_l|}{B_l}&\le\frac{E_l[1]}{B_l}
   <\frac{2^{1551}}l .\label{eq:beta-one}
\end{align}
Indeed the product is at most $\exp((5/2)65/(l-65))<2$,
and $64!\le2^{384}$. Also $l^{3/2}B_l\to\Gamma(3/2)$
by $u=t/l$ and dominated convergence, using
$(1-t/l)^{l-1}\le e^{-t/2}$ on $0\le t\le l$ for $l\ge2$.
Consequently $Z_l$ and its conjugate are independent solutions.
After scaling by $l^{3/2}/9^l$ their two successive rows have
determinant tending to $\Gamma(3/2)^2(\bar\rho-\rho)\ne0$.
Compare the expansion of $a_l$ in this basis with
\eqref{eq:deltaphaseapproxV} at $l$ and $l+1$. The bounded inverse
of the scaled two-row matrix forces the two constant multipliers
to be $\gamma/\Gamma(3/2)$ and its conjugate. Backward recurrence
extends the equality to $l=66$.
\end{proof}

\subsection{An adaptive exclusion and an exact algebraic threshold}
We apply the formula to $n\ge10^{1000}$, which includes all
remaining candidates by Theorem~\ref{thm:uniform-cubic-certificate}.
Put $q=6n+1$. Choose $p\equiv3n\bmod2$ minimizing $|q\xi-p|$,
with the smaller choice in case of a tie. Write
\[
        k=(p-3n)/2,\qquad \omega=\pi(q\xi-p)/2.
\]
Then $|\omega|\le\pi/2$. For $l\ge10^{1000}$ and every $J\ge1$
we have
\begin{equation}\label{eq:beta-sharp}
 \frac1{7l^{3/2}}<|F_l[J]|<\frac3{l^{3/2}},\qquad
 |\arg F_l[J]|<10^{-6},
\end{equation}
using the principal argument. Indeed \eqref{eq:beta-one} applies
also to the partial sums by the absolute majorant. Its right side
is below $10^{-8}$ here. The argument bound follows by dividing
the imaginary part by the real part. For the size use
\[
 \frac1{6l^{3/2}}<B_l<\frac2{l^{3/2}}.
\]
For the lower bound integrate only over $[0,1/l]$ and use
$(1-1/l)^{l-1}\ge e^{-1}>1/4$. For the upper bound integrate
$u^{1/2}e^{-(l-1)u}$ over $[0,\infty)$.
The same estimates hold with $F_l$ in place of $F_l[J]$.

\begin{corollary}[Exclusion at any truncation]\label{cor:beta-early}
For $1\le J\le\sqrt n$, put $l=3n$, $U=F_l[J]/B_l$.
If $D(n)=0$, then
\begin{equation}\label{eq:beta-early}
 \left|\operatorname{Im}(e^{\mathrm i\omega} U)\right|
 \le
 \frac{E_l[J]}{B_l}+\frac{128}{l^J}.
\end{equation}
For fixed $J$ the right side is $O_J(n^{-J})$ and the two
rational inputs $U\in\mathbb Q(\mathrm i\sqrt2)$ and $E_l[J]/B_l$
can be computed by $O(J+65)$ field operations, without generating
$a_n$ or $a_{3n}$.
\end{corollary}
\begin{proof}
We have
\begin{equation}\label{eq:beta-phase-identity}
      (3n+1/2)\theta-\pi/4=k\pi-\pi/2+\omega .
\end{equation}
In fact $\omega=(3n+1/2)\theta+\pi/4-k\pi$.
The phase of $\gamma$ equals $\theta/2-\pi/4$ modulo $\pi$.
Substitute \eqref{eq:beta-exact} into the equality and take
absolute values. The term at $3n$ gives
$|\operatorname{Im}(e^{\mathrm i\omega} F_{3n})|
 \le9^{-2n}|F_n|$.
Use $|F_n|/B_{3n}<18\cdot3^{3/2}<128$ and
$J\log(3n)\le\sqrt n\log(3n)\le n<2n\log9$.
The middle inequality holds already at $10^7$ and persists
by differentiation. The triangle inequality proves
\eqref{eq:beta-early}. For the operations and order estimate use
\begin{align*}
 \frac{B(j+3/2,l)}{B_l}
 &=\prod_{a=0}^{j-1}\frac{a+3/2}{l+a+3/2},\\
 \frac{B(J+3/2,l-65)}{B_l}
 &=\frac{B(J+3/2,l)}{B_l}
    \prod_{a=1}^{65}\left(1+\frac{J+3/2}{l-a}\right).
\end{align*}
The first products are computed successively. Each new coefficient
in \eqref{eq:beta-c} has at most four preceding terms.
\end{proof}

For the exact test let $b$ be any nonnegative integer, put
$\sigma_n=2^{-bn}$ and define
\begin{align*}
 J_b(l)&=\begin{cases}
       4l & b=0,\\
       2^{2b+4}l & b\ge1,
       \end{cases}
 & W_l&=F_l[J_b(l)],\\
 V&=(9\rho)^{3n}W_{3n}-(9\rho)^n W_n,
 & M&=V\overline V,\qquad N=\operatorname{Im}(\rho V^2)/\sqrt2 .
\end{align*}
The numbers $M,N$ are rational, since the calculation of $V$ uses
only $\mathbb Q(\mathrm i\sqrt2)$.

\begin{theorem}[A rational comparison at a single index]\label{thm:beta-threshold}
For each $n\ge10^{1000}$ and every $b\ge0$ as above,
\[
 \begin{array}{rcl}
 D(n)=0 &\Longrightarrow&0\le M+N\sqrt2<\sigma_n^2/100,\\
 D(n)\ne0 &\Longrightarrow&M+N\sqrt2>1.
 \end{array}
\]
In particular $D(n)=0$ is equivalent to
$M+N\sqrt2<\sigma_n^2$. This last comparison uses only rational
arithmetic after separating signs and squaring.
\end{theorem}
\begin{proof}
First we prove the error bound, valid for $l\ge10^7$,
\begin{equation}\label{eq:beta-loss}
        9^l E_l[J_b(l)]<2^{-(b+1/3)l}.
\end{equation}
For integral $H\ge1$ take $J=Hl$. By maximizing
$u^H(1-u)$ at $u=H/(H+1)$ we obtain
\[
 B(J+3/2,l-65)\le
 \left(\frac{H^H}{(H+1)^{H+1}}\right)^{l-66}.
\]
Indeed after extracting $(u^H(1-u))^{l-66}$ the remaining
factor is $u^{66H+1/2}\le1$.
At $H=4$, $4^4/5^5=256/3125$ lies between $1/16$ and
$1/12$. Thus
\[
 9^l E_l[4l]\le2^{1100+384+192+264} l^{64}(3/4)^l
 <2^{-l/3}.
\]
Here $4l+1\le8l$, $(3/4)^5<2^{-2}$ and
$1940+64\log_2 l<l/15$ at $10^7$ and thereafter by differentiation.
At $H=2^{2b+4}$ with $b\ge1$ use $H^H/(H+1)^{H+1}<1/H$,
$Hl+1\le2Hl$ and $9<16$. Then the base-two logarithm of
$9^l E_l[Hl]$ is at most
\[
 1100+384+64(2b+5)+64\log_2 l+66(2b+4)-2bl
 =2068+260b+64\log_2 l-2bl.
\]
For $b=1$ the constant and logarithmic terms sum to less than
$2l/3$ at $10^7$ and thereafter. For larger $b$ the available
margin increases by $l-260$ at each step. This proves
\eqref{eq:beta-loss}.

Set $\widehat D=2\operatorname{Re}(\gamma V)/\Gamma(3/2)$
and $L_0=2|\gamma|/\Gamma(3/2)$. From
$|\gamma|^2=81\sqrt2/(32\pi^3)$ we obtain
$L_0^2=81\sqrt2/(2\pi^4)$ and $1/2<L_0<1$, using
$3<\pi<22/7$ and $7/5<\sqrt2<3/2$. Consequently
\begin{equation}\label{eq:beta-integer}
 |D(n)-\widehat D|
 \le L_0(9^n E_n[J_b(n)]+9^{3n}E_{3n}[J_b(3n)])
 <2^{1-n/3}\sigma_n .
\end{equation}
As $(\gamma/|\gamma|)^2=-\mathrm i\rho$, squaring the real
part gives
\[
          \widehat D^2=(L_0^2/2)(M+N\sqrt2).
\]
If $D(n)=0$, the last two displays give the first alternative.
Otherwise the integer $D(n)$ has absolute value at least one,
so $|\widehat D|>9/10$ and $M+N\sqrt2>2(9/10)^2>1$.
\end{proof}

\subsection{The signed displacement and equivalent windows}
Take $W_l$ and $\sigma_n$ at the chosen $b$ and put
$A_l=|W_l|$, $\varphi_l=\arg W_l$. Define
\begin{align*}
 h&=9^{-2n}A_n/A_{3n},&
 \tau&=9^{-3n}/A_{3n},\\
 \delta&=\omega+\varphi_{3n},&
 \chi&=\frac{(k-1)\pi+\theta}{3}
                +\varphi_n-\frac{\varphi_{3n}}3 .
\end{align*}
Let $z_0^*=0$ and compute
\begin{equation}\label{eq:beta-iteration}
 z_{r+1}^*=\arcsin\!\left((-1)^k h
                   \cos(\chi+z_r^*/3)\right),\qquad 0\le r\le b ,
\end{equation}
with the real inverse sine taking values in $[-\pi/2,\pi/2]$.

\begin{theorem}[Equivalent exponentially narrow windows]\label{thm:beta-window}
For $n\ge10^{1000}$ and each integer $b\ge0$ separately, one has
\begin{equation}\label{eq:beta-window}
 D(n)=0 \quad\Longleftrightarrow\quad
 \left| q\xi-p-\frac2\pi(z_{b+1}^*-\varphi_{3n})\right|
             <\frac{\sigma_n\tau}{4\pi}.
\end{equation}
Here $\tau\asymp n^{3/2}9^{-3n}$ and $h\asymp 9^{-2n}$ with
absolute constants. The displacement $z_{b+1}^*$ has magnitude
between $h/5$ and $2h$. It is negative precisely when
$p\equiv2\bmod3$. At a solution the number $\delta$ has this
same sign and
\[
                  h/6<|\delta|<3h.
\]
\end{theorem}
\begin{proof}
The two order estimates follow directly from \eqref{eq:beta-sharp}.
In particular
\begin{align*}
 h&<110\cdot9^{-2n}<2^{-n},\\
 \tau/h&<7n^{3/2}9^{-n}<10^{-6},\\
 h^2/\tau&<328n^{-3/2}9^{-n}<10^{-6}.
\end{align*}
For the third inequality use
$h^2/\tau=9^{-n}A_n^2/A_{3n}$ and
$63\cdot3^{3/2}<328$. Put
\[
         f(t)=(-1)^k\sin t-h\cos(\chi+t/3).
\]
By \eqref{eq:beta-phase-identity},
\[
 (3n+1/2)\theta-\pi/4+\varphi_{3n}=k\pi-\pi/2+\delta .
\]
Dividing by three and adding
$\theta/3-\pi/6+\varphi_n-\varphi_{3n}/3$ gives
$(n+1/2)\theta-\pi/4+\varphi_n=\chi+\delta/3$.
Thus the common undetermined sign of $\gamma$ cancels on taking
absolute values and
\begin{equation}\label{eq:beta-test-f}
                 |\widehat D|= L_0\,|f(\delta)|/\tau .
\end{equation}

Write $G_*(t)$ for the right-hand side of
\eqref{eq:beta-iteration} with argument $t$.
Its absolute value is at most $2h$, since the derivative of
$\arcsin$ on $[-h,h]$ is at most $1/\sqrt{1-h^2}<2$.
Its derivative is bounded by $2h/3<h$. On $[-2h,2h]$ it
therefore has a unique fixed point $z_*$, and
\begin{equation}\label{eq:beta-contraction}
 f(z_*)=0,\qquad
 |z_{b+1}^*-z_*|\le h^{b+1}|z_*|
 \le 2h^{b+2}<2\cdot10^{-6}\sigma_n\tau.
\end{equation}
The last inequality uses $h^b\le2^{-bn}$.

Suppose first $D(n)=0$. By \eqref{eq:beta-integer} and
\eqref{eq:beta-test-f}, $|f(\delta)|<10^{-5}\sigma_n\tau$.
Since $|\delta|\le\pi/2+10^{-6}$ and
$|\sin\delta|\le h+10^{-5}\sigma_n\tau<2h$, the part with
$|\delta|\ge\pi/2$ is excluded. On the remaining interval use
$|\sin\delta|\ge2|\delta|/\pi$ to get $|\delta|<4h$.
For $|t|\le4h$, the derivative
$f'(t)=(-1)^k\cos t+(h/3)\sin(\chi+t/3)$ has magnitude at
least $1-8h^2-h/3>1/2$. The mean value theorem and
\eqref{eq:beta-contraction} give
\[
 |\delta-z_{b+1}^*|
 \le2|f(\delta)|+2\cdot10^{-6}\sigma_n\tau
 <\sigma_n\tau/8,
\]
which is the window after multiplication by $2/\pi$.
Conversely this bound on $|\delta-z_{b+1}^*|$ gives
$|\delta-z_*|<\sigma_n\tau/7$. Since
$|f'|\le1+h/3<2$, \eqref{eq:beta-test-f} yields
$|\widehat D|<2\sigma_n/7$. By \eqref{eq:beta-integer} the
integer $D(n)$ then has absolute value less than one.

It remains to determine the sign. At $|t|\le2h$ the argument
$\chi+t/3$ differs from $((k-1)\pi+\theta)/3$ by less than
$10^{-5}$, by \eqref{eq:beta-sharp}.
The function $(-1)^k\cos(((k-1)\pi+\theta)/3)$ has period
three in $k$. For $k=0,1,2$ it is respectively
\[
 \cos((\theta-\pi)/3),\qquad -\cos(\theta/3),\qquad
 \cos((\theta+\pi)/3).
\]
We have $0<\theta<3/4$ since
$\cos(3/4)\le1-(3/4)^2/2+(3/4)^4/24<7/9$.
The first entry is greater than $1/2$ and the second is less
than $-1/2$. The last is
$\sin(\pi/6-\theta/3)>\sin(1/4)>1/4-1/384>0.24$.
Hence every noninitial iterate has magnitude greater than $h/5$
by $|\arcsin y|\ge |y|$, and has negative sign exactly for
$k\equiv1\bmod3$. Since $p=2k+3n$, this means $p\equiv2\bmod3$.
Finally $\sigma_n\tau/8<h/10^6$ gives the asserted sign and
bounds at the solution.
\end{proof}

The centre in \eqref{eq:beta-window} is recalculated at each $b$.
The size of the displacement due to $a_n$ is much larger than the
permitted error in the phase. In particular, testing only proximity
to a zero of the leading oscillation omits a signed term.
Corollary~\ref{cor:beta-early} permits early rejection by a short
computation. The exact fallback uses a number of coefficients
linear in $n$ for fixed $b$ and makes no general speed claim over
the integer recurrence. The equivalent windows do not by themselves
prove that every remaining candidate misses them.

\subsection{One possible index for each convergent}
For an ordinary continued fraction convergent $P'/Q'$ to $\xi$,
write $\lambda$ for its next partial quotient. Let
$\kappa=11\sqrt2/(16\pi)$ as in Corollary~\ref{cor:window}.
That corollary and the certificate there give
$309/1000<\kappa<310/1000$.

\begin{corollary}[A next-quotient exclusion]\label{cor:beta-unique-g}
Every solution $n>1$ yields a convergent $P'/Q'$ from below with
$Q'\ge7$. Its next partial quotient determines the cancelled
factor uniquely by
\[
    g=\left\lfloor\sqrt{\kappa\lambda}+1/2\right\rfloor,
 \qquad
    q=gQ',\quad p=gP',\quad n=(gQ'-1)/6 .
\]
Here $\gcd(gQ',6)=1$ and $gQ'\equiv1+6gP'\bmod12$.
Necessarily either $\lambda\in\{2,3\}$ and $g=1$, or
$\lambda\ge79$ and $g\ge5$. In either case the stronger test
\begin{equation}\label{eq:beta-short}
 6<(Q')^2\left(\frac{\kappa}{Q'(Q'\xi-P')}-g^2\right)
                         <\frac{701}{100}
\end{equation}
holds. The sign in Theorem~\ref{thm:beta-window} is determined
by $P',Q'$ alone. The negative case occurs when
$P'\equiv 2Q'\bmod3$.
\end{corollary}
\begin{proof}
In Corollary~\ref{cor:window} the integer $p$ has the prescribed
parity and $0<q\xi-p<1$. Thus it is the minimizing representative
here. Its reduced fraction lies strictly between $2/3$ and $3/4$,
since $2/3<\theta<3/4$, $3<\pi<22/7$ and
$0<\xi-p/q<q^{-2}$ with $q>10^{30}$. The lower bound on $\theta$
uses $\arcsin(1/3)>1/3$ and the upper bound was proved above.
Consequently
$Q'=4(3P'-2Q')+3(3Q'-4P')\ge7$.

Write $s=1/(Q'(Q'\xi-P'))$. The continued fraction identity
from Theorem~\ref{thm:uniform-cubic-certificate}, now applied to
$\xi$ itself, gives $\lambda<s<\lambda+2$ by the two tails.
Indeed $\xi$ is irrational since $\rho$ is not a root of unity,
as its trace $14/9$ is not integral. By Corollary~\ref{cor:window},
\[
   1-\frac7{q^2}<\frac{g^2}{\kappa s}<1-\frac6{q^2}.
\]
Taking reciprocals, subtracting one and multiplying by $q^2$
gives \eqref{eq:beta-short}, using
$7/(1-7/q^2)<701/100$. Therefore
\[
 g^2-0.62<\kappa\lambda
        <g^2+\frac{701}{100\cdot49}<g^2+0.15 .
\]
These bounds lie strictly between $(g-1/2)^2$ and $(g+1/2)^2$
for every positive $g$, proving the rounding assertion.
Since $q=6n+1$ and $p\equiv3n\bmod2$, the two congruence tests
follow. In particular $g$ is either one or at least five.
For $g=1$ the interval $(0.38,1.15)$ excludes $\lambda=1$
and every $\lambda\ge4$. For $g\ge5$ we have
$\lambda>24.38/0.31>78$. Finally $gQ'\equiv1\bmod3$
gives $p\equiv P'/Q'\bmod3$, proving the sign rule.
\end{proof}

Thus the next quotient and two congruences provide an initial
filter. After \eqref{eq:beta-short} one can increase $J$ in
\eqref{eq:beta-early} and reserve the exact comparison for
surviving indices. No distribution law for the partial quotients
is used.
\begin{theorem}[Two possible values for each factor]\label{thm:beta-two}
For the notation of Corollary~\ref{cor:beta-unique-g} one has
\[
 Q'\ge39,\qquad g\equiv Q'-6P'\pmod{12},\qquad
 \lambda\in\{\lfloor g^2/\kappa\rfloor-1,\lfloor g^2/\kappa\rfloor\}.
\]
In particular the set of positive integers allowed as next partial
quotients has natural density zero. Up to $1000$ the two-value
test with $\gcd(g,6)=1$ leaves exactly
\[
 2,3,\quad 79,80,\quad 157,158,\quad 389,390,\quad
 545,546,\quad 932,933 .
\]
These are necessary possibilities. The statement counts distinct
values, without an assertion on their frequency along the continued
fraction of $\xi$.
\end{theorem}
\begin{proof}
The Taylor coefficients of $\arcsin t$ at odd powers $2j+1$
are $\binom{2j}j/(4^j(2j+1))$. They decrease since their
successive ratio is $(2j+1)^2/((2j+2)(2j+3))<1$. Consequently
\[
 \frac13+\frac1{162}<\arcsin(1/3)<
 \frac13+\frac1{162}+\frac3{40\cdot3^5}\frac98 .
\]
Using $3.14<\pi<22/7$ gives $0.716<\xi<0.717$.
Since $0<\xi-P'/Q'<q^{-2}$ and $q>10^{30}$, it follows that
$5/7<P'/Q'<23/32$. Both differences below are positive integers,
so
\[
 Q'=32(7P'-5Q')+7(23Q'-32P')\ge39 .
\]
The residue of $Q'-6P'$ is a unit modulo 12 by
$g(Q'-6P')\equiv1\bmod12$. Each such unit squares to one,
proving the residue assertion.

Let $Q_-$ be the preceding denominator and write the complete
quotient as $\lambda+\beta$ with $0<\beta<1$. Substituting this
quotient in the continued fraction and using the determinant one
in absolute value gives
\[
 s=\frac1{Q'(Q'\xi-P')}=\lambda+\beta+\frac{Q_-}{Q'}.
\]
Now \eqref{eq:beta-short} yields
\[
 0<s-\frac{g^2}{\kappa}
 <\frac{701}{100\kappa(Q')^2}
 <\frac{23}{(Q')^2}<\frac1{Q'}\le\frac{Q_-}{Q'} .
\]
The preceding denominator thus removes the possibility of rounding
above $g^2/\kappa$. More precisely,
$\lambda<g^2/\kappa<s<\lambda+2$, which proves the two-value test.
For $1\le\lambda\le L$ we obtain $g<\sqrt{\kappa(L+2)}$.
In every six consecutive integers there are two choices coprime
to six. Thus the number of distinct allowed values is at most
\[
 \frac23\sqrt{\kappa(L+2)}+4 .
\]
Dividing by $L$ gives the density assertion. For any prescribed
residue $Q'-6P'\bmod12$ the corresponding bound is
$\sqrt{\kappa(L+2)}/6+2$.

For $L=1000$ the only possible $g$ are $1,5,7,11,13,17$.
To verify the floors with rational endpoints, set
$T_a(x)=\sum_{j=0}^{a}(-1)^jx^{2j+1}/(2j+1)$.
In $\pi=16\arctan(1/5)-4\arctan(1/239)$ bound each arctangent
between $T_9$ and $T_{10}$, reversing the bounds for the negative
term. This identity follows from
$\tan(2\arctan(1/5))=5/12$ and
$\tan(4\arctan(1/5))=120/119$ by angle subtraction in
$(0,\pi/2)$. Squaring endpoints gives
$1414213562<10^9\sqrt2<1414213563$. Substitution yields
$3.2311875<1/\kappa<3.2311877$. Multiplying both endpoints by
the six squares gives the same floors $3,80,158,390,546,933$,
respectively.
\end{proof}

\subsection{An exact test on the remaining continued fraction}
\label{sec:joint-tail}
The two-value test in Theorem~\ref{thm:beta-two} uses the next
partial quotient. We now retain the entire remaining tail. The
centre of the test below uses the convergent and the recurrence
coefficients. It does not use the subsequent partial quotients.
We give an exact finite test and also a much longer interval of
forced agreement between two continued fractions. Figure~\ref{fig:joint-test}
separates the finite calculation from the tests for an arbitrary index.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,box/.style={draw,rounded corners=1.5pt,
text width=4cm,align=center,font=\footnotesize,inner sep=4pt},
edge/.style={-{Stealth[length=1.6mm]},thin}]
\node[box] (p) at (0,0) {Convergent and factor\\Corollary~\ref{cor:beta-unique-g}};
\node[box] (w) at (5,0) {Exact phase window\\Theorem~\ref{thm:beta-window}};
\node[box] (l) at (10,0) {Logarithmic forms\\Baker and W\"ustholz \cite{BW93}};
\node[box] (a) at (0,-1.7) {Two possible digits\\Theorem~\ref{thm:beta-two}};
\node[box] (b) at (5,-1.7) {Tail comparison\\Theorem~\ref{thm:joint-tail}};
\node[box] (c) at (10,-1.7) {Rational boundaries\\Lemma~\ref{lem:rotation-baker}};
\node[box] (d) at (0,-3.55) {Exclusion through $10^{20000000}$\\Theorem~\ref{thm:phase-extension}};
\node[box] (e) at (5,-3.55) {Necessary prefix\\Theorem~\ref{thm:forced-digits}};
\node[box,fill=black!3] (f) at (10,-3.55) {Exact Farey interval\\Theorem~\ref{thm:farey-exact}};
\draw[edge](p)--(a);\draw[edge](a)--(b);\draw[edge](w)--(b);
\draw[edge](l)--(c);\draw[edge](a)--(d);\draw[edge](b)--(e);
\draw[edge](c.south west)--(7.5,-2.56)--(e.north east);
\draw[edge](c)--(f);\draw[edge](b.south east)--(7.5,-2.56)--(f.north west);\fill (7.5,-2.56) circle (1.3pt);
\end{tikzpicture}
\caption{The three conclusions use different precisions. The finite
exclusion uses the necessary inequalities on the two tails. The
prefix and Farey tests also use separation from rational endpoints.}
\label{fig:joint-test}
\end{figure}

Write $\xi=[0;a_1',a_2',\ldots]$ and use a prime on these digits to
distinguish them from the sequence in the conjecture. Consider a
convergent $P/Q$ from below, indexed by $j$, with previous denominator
$Q_-$ and next partial quotient $\lambda=a_{j+1}'$. Put
\[
 u=Q_-/Q,\qquad t=[0;a_{j+2}',a_{j+3}',\ldots],\qquad s=\lambda+u+t .
\]
First require $Q\ge39$. Compute $g=\lfloor\sqrt{\kappa\lambda}+1/2\rfloor$
and retain only the cases
\begin{align}
 &g>0,\quad (g,6)=1,\quad g\equiv Q-6P\pmod{12},
 \quad \lambda<g^2/\kappa<\lambda+2,
 \label{eq:admit-q}\\
 &q=gQ,\quad p=gP,\quad n=(q-1)/6>10^{10000000}. \notag
\end{align}
Since $g^2\equiv1\bmod12$, we have $q\equiv1+6p\bmod12$.
In particular $n$ is integral and $p\equiv3n\bmod2$.
We also require
\begin{equation}\label{eq:admit-tail}
  6<Q^2(\kappa s-g^2)<701/100 .
\end{equation}
These necessary conditions follow from Corollary~\ref{cor:beta-unique-g}
and Theorem~\ref{thm:beta-two}. The determinant identity gives
\[
 d=q\xi-p=\frac{g}{Qs}=\frac{g^2}{qs},\qquad
 \frac{1}{4q}<d<\frac{1}{3q}.
\]
Indeed $g^2/s=\kappa/(1+(\kappa s-g^2)/g^2)$ lies between
$0.309/(1+7.01/39^2)$ and $0.310$. This also proves that $p$ is
the minimizing integer of the required parity.

Use $b=0$ in Theorem~\ref{thm:beta-window}. Thus
$W_l=F_l[4l]$, $\varphi_l=\arg W_l$, $A_l=|W_l|$ and
$\tau=9^{-3n}/A_{3n}$. Use $k=(p-3n)/2$ and the definitions of
$h,\chi$ preceding that theorem. Set
\[
 d_*=\frac2\pi\big(\arcsin((-1)^k h\cos\chi)-\varphi_{3n}\big).
\]
Reject the candidate if $d_*\notin(1/(5q),1/(2q))$.
For all remaining candidates put
\[
 s_*=\frac{g}{Qd_*},\qquad t_*=s_*-\lambda-u,\qquad
 Y=9^{3n},\qquad L=\lceil\log_2 Y\rceil .
\]
Here $t_*$ is a real number and has not yet been assumed to belong
to $(0,1)$. In particular its construction does not copy the unknown
tail into the target.

\begin{theorem}[A finite tail comparison]\label{thm:joint-tail}
Every further solution passes all the preceding tests. For a
retained candidate the following are equivalent.
\begin{enumerate}
\item $D(n)=0$.
\item $|t-t_*|< Qs s_*\tau/(4\pi g)$.
\item $|\lfloor2^L t\rfloor-\lfloor2^L t_*\rfloor|\le1$.
\end{enumerate}
In the third condition the two real numbers can instead be
approximated separately to error at most $2^{-L-4}$ and compared
at tolerance $2^{-L-1}$. There is no rounding decision at equality.
\end{theorem}
\begin{proof}
For a solution, the proof of Theorem~\ref{thm:beta-window} gives a
stronger estimate than membership in the stated window.
With $\delta=\pi d/2+\varphi_{3n}$ and $f$ as there,
\[
 |f(\delta)|=\tau|\widehat D|/L_0
 <2^{2-n/3}\tau
\]
by \eqref{eq:beta-integer} and $L_0>1/2$. Both $\delta$ and the
fixed point $z_*$ lie in $[-4h,4h]$, where $|f'|>1/2$.
The error of the first iterate is at most $2h^2$.
It follows that
\[
 |d-d_*|\le\frac2\pi(2|f(\delta)|+2h^2)
         <2^{-n/4}\tau ,
\]
using $h^2/\tau<328 n^{-3/2}9^{-n}$.
Since \eqref{eq:beta-sharp} gives
\[
 n^{3/2}/Y<\tau<37n^{3/2}/Y ,
\]
this proves that the rejection on $d_*$ is safe.
For any retained candidate $3g^2<s<4g^2$ and
$2g^2<s_*<5g^2$. Direct subtraction gives
\[
 t-t_*=\frac{Qs s_*}{g}(d_*-d),\qquad
 6qg^2<\frac{Qs s_*}{g}<20qg^2 .
\]
Theorem~\ref{thm:beta-window} at $b=0$ proves the first equivalence.

For a solution, $g\le q\le7n$ gives
\[
 |t-t_*|<20(7n)^3\,2^{-n/4}\,37n^{3/2}/Y
       < 2^{-L-3}.
\]
The last inequality follows from $2^L<2Y$ and
$2^{n/4}>16\cdot20\cdot343\cdot37n^{9/2}$, already true at
$10^7$ and increasing in ratio thereafter. If $D(n)\ne0$, the
negation of the second condition gives instead
\[
 |t-t_*|\ge 6qg^2\tau/(4\pi)> 4\cdot 2^{-L}.
\]
The first bound permits at most a unit difference between floors.
Such a difference implies $|t-t_*|<2\cdot2^{-L}$, contradicting
the second bound. Independent approximation errors of $2^{-L-4}$
sum to $2^{-L-3}$, which preserves the test at the stated tolerance.
\end{proof}

\subsection{A forced continuation of the fraction}
To transfer a bound on the real coordinate to regular continued
fractions, we must rule out crossing the rational boundary of a
cylinder, even when a digit is very large.

\begin{lemma}\label{lem:rotation-baker}
Put $M_0=2\cdot10^{11}$. For integers $0\le a\le b$, $b\ge1$,
\[
             |\xi-a/b|>(4b)^{-M_0}.
\]
For the tail $t$ in Section~\ref{sec:joint-tail} and
integers $0\le c\le d'$, $d'\ge1$,
\[
             |t-c/d'|>(24q^2d')^{-M_0}.
\]
\end{lemma}
\begin{proof}
Use the explicit linear form bound of Baker and W\"ustholz
\cite{BW93} in the normalization of \cite[pp.~5--6]{WustholzSurvey}.
For $r$ logarithms whose algebraic arguments generate a field of
degree $d_0$, write
\[
 h'(z)=\max(h(z),|\log z|/d_0,1/d_0),
 \quad C(r,d_0)=18(r+1)!\,r^{r+1}(32d_0)^{r+2}\log(2rd_0),
\]
where $h$ is absolute logarithmic height. For nonzero algebraic
arguments different from one, a nonzero integer linear form in
the chosen logarithms has log absolute value greater than
$-C(r,d_0)\log B\prod_i h'(z_i)$ if $B$ bounds the absolute
coefficients and $B\ge e$. Indeed $\log B$ bounds the modified
height of the linear form after removing a common factor.

Take the principal logarithms of $\rho$ and $-1$, and form
\[
 \mathcal L=2b\log\rho+(b-2a)\log(-1)=2\pi\mathrm i b(\xi-a/b).
\]
The field is $\mathbb Q(\mathrm i\sqrt2)$ and the primitive
minimal polynomial of $\rho$ is $9X^2-14X+9$. Its roots have
modulus one, so $h(\rho)=(\log 9)/2$. Its nonintegral trace
prevents $\rho$ from being a root of unity. Thus the form
is nonzero. Both modified heights are less than two. For
$B=4b$ we have $C(2,2)<3.1\cdot10^{10}$ and $2\pi b<(4b)^2$.
This proves the first inequality. If $b-2a=0$ it follows directly
from $\xi-1/2=\theta/\pi>1/5$.

Let $P_-$ be the preceding numerator. The map
\[
       T(v)=\frac{P(\lambda+v)+P_-}{Q(\lambda+v)+Q_-}
\]
sends $t$ to $\xi$, has derivative of absolute value at most one
on $[0,1]$ by the determinant identity, and sends $c/d'$ to a
rational in $[0,1]$ with denominator at most
$Q(\lambda+2)d'<6q^2d'$. Indeed $\lambda<g^2/\kappa<4g^2$
and $Qg^2\le q^2$. Apply the first inequality to the image and
use the mean value theorem.
\end{proof}

\begin{theorem}[Forced continued fraction digits]\label{thm:forced-digits}
If $D(n)=0$ with $n>1$, the target $t_*$ of
Theorem~\ref{thm:joint-tail} belongs to $(0,1)$ and is on the
same side as $t$ of every rational of denominator at most
\[
                   H=\exp(n/10^{11}).
\]
In particular the two continued fractions agree through every
prefix of $t$ whose last denominator is at most $H/2$. They
agree in at least $\lfloor(\log_{10}n)/14\rfloor$ partial
quotients after their initial zeros.
\end{theorem}
\begin{proof}
At a solution the proof of Theorem~\ref{thm:joint-tail} gives
$|t-t_*|<2^{-L-3}<e^{-6n}$. For $d'\le H$, we have
$\log(24q^2d')\le2n/10^{11}$ by $q\le7n$ and the lower bound
on $n$. Thus Lemma~\ref{lem:rotation-baker} puts every rational
in $[0,1]$ of this height at distance greater than $e^{-4n}$
from $t$. Neither zero nor one can be crossed.
For a prefix of $t$ with successive convergents $c_{i-1}/d_{i-1}$
and $c_i/d_i$ the endpoints are
\[
        \frac{c_i}{d_i},\qquad
        \frac{c_i+c_{i-1}}{d_i+d_{i-1}} .
\]
This follows by letting the residual tail vary between zero and one
in the fractional linear formula for that prefix. Their denominators
are at most $2d_i$. Hence $t_*$ belongs to the same open cylinder
when $d_i\le H/2$.

Put $d_0=1$ for the initial zero. At every
$i\ge0$ the continued fraction determinant gives
$|t-c_i/d_i|<1/(d_i d_{i+1})$. Thus
$d_{i+1}<(24q^2d_i)^{M_0}$ by Lemma~\ref{lem:rotation-baker}.
Writing $B_i=\log(24q^2d_i)$ gives $B_{i+1}\le(M_0+1)B_i$.
If $i\le(\log_{10} n)/14$, then
\[
 \log(2d_i)\le B_i\le (10^{12})^i\log(24q^2)
 \le n^{6/7}\log(1176n^2)<n/10^{11}.
\]
For the last inequality, put $y=\log n$ and compare
$e^{y/7}$ with $10^{11}(\log1176+2y)$ at
$y=10^7\log10$ and thereafter by their logarithmic derivatives.
This proves the asserted length without assuming bounded digits.
\end{proof}

The test at the end of Theorem~\ref{thm:joint-tail} has a
converse even at a rounding boundary. The forced continued fraction
prefix alone gives a necessary condition. Its length does not
imply that the actual tail of this fixed rotation ever differs
from the required prefix.

\subsection{Exclusion using both sides of a convergent}
\label{sec:phase-extension}
\begin{theorem}\label{thm:phase-extension}
The only positive solution of $a_{3n}=a_n$ with
$n\le10^{20000000}$ is $n=1$. Consequently any further solution
would force agreement in at least $1428571$ partial quotients
in Theorem~\ref{thm:forced-digits}.
\end{theorem}
\begin{proof}
Theorem~\ref{thm:uniform-cubic-certificate} covers the first
$10^{10000000}$ indices. Here we extend the exclusion of equality
only. Use $E=20000000$, $N=133000512$, $S=2^N$. The following
calculation consists of an interval enclosure followed exclusively
by integer checks. Intermediate fingerprints in this proof are
residues modulo $1000000007$.

\smallskip\noindent\emph{Enclosure and coverage.}
At $N+160$ bits of working precision, enclose
\[
       S\left(\frac12+\frac{2\arcsin(1/3)}{\pi}\right)
\]
by real ball arithmetic, starting with exact integers. Take the
unique integer $A$ in the floor of the ball and check that the
entire ball is strictly between $A$ and $A+1$. One obtains
$A\equiv156418152$. Let $m=38829000$, $H=m-48=38828952$.
Propose $m$ positive continued fraction entries $x_i$ from
$A/S$ after the initial zero. In order to verify them for the
whole enclosure, form
\[
 M_h=\prod_{i=1}^h\begin{pmatrix}x_i&1\\1&0\end{pmatrix}
     =\begin{pmatrix}Q_h&Q_{h-1}\\P_h&P_{h-1}\end{pmatrix}.
\]
The product starts with the identity for $h=0$ and is ordered
from left to right with increasing $i$. Split the range at its
midpoint recursively and multiply the left and right products,
using ordinary column updates on ranges of length at most $256$.
At $h=H$ check $Q_H>6\cdot10^E+1$ by integer comparison. The bit
length of $Q_H$ is $66470365$, and the residues of $(Q_H,P_H)$
are $(613868052,720543168)$. Append the last $48$ entries and
for $e=0,1$ compute
\[
 \binom{u_e}{v_e}=M_m^{-1}\binom{S}{A+e}
 =(-1)^m\binom{P_{m-1}S-Q_{m-1}(A+e)}{Q_m(A+e)-P_m S}.
\]
In both cases $u_e>v_e>0$. The computed residue pairs are
$(504703361,312880422)$ and $(400436220,611309050)$.
The strict inequalities persist by linearity on the intervening
segment. Thus $v/u\in(0,1)$ is a valid tail for every point in
the enclosure. This certifies $x_i=a_i'$ independently of how
the entries were proposed. Denominators are nondecreasing, so
$Q=q/g\le6\cdot10^E+1$ forces $j<H$. Only even $j$ can occur
because the convergent is from below.

\smallskip\noindent\emph{Integer and interval tests.}
Use $B=10^{15}$ and $K=309483733679005$ as in
Theorem~\ref{thm:uniform-cubic-certificate}, so $K<B\kappa<K+1$.
At each even $0\le j<H$ use $\lambda=x_{j+1}$. Find $g\ge0$
by rounding $\sqrt{K\lambda/B}$ to the nearest integer, verifying
\[
 (2g-1)^2B\le4K\lambda\quad(g>0),\qquad
              4(K+1)\lambda<(2g+1)^2 B .
\]
The upper check succeeds in every case, so the rounded value
is correct for $\kappa$ itself. A square root in floating point
only initializes the search. Test successively
\[
 g>0,\quad (g,6)=1,\qquad
 K\lambda<Bg^2<(K+1)(\lambda+2),\qquad
 g\equiv Q_j-6P_j\pmod {12}.
\]
The residue test needs only the product recurrence modulo $12$.
The maximum entry is $52376809$, and even the coarser bound
$\lambda<2^{32}$ gives $g\le65536$. For a putative solution in
the new range, $Q_j=(6n+1)/g>10^8$. Consequently
\eqref{eq:admit-tail} implies $|\kappa s-g^2|<10^{-11}$.

For each retained index bound both terms
\[
 u=[0;x_j,x_{j-1},\ldots,x_1],\qquad
 t=[0;x_{j+2},x_{j+3},\ldots]
\]
with $u=0$ for $j=0$. Use $h=1,2,4,8,48$ terms on each side,
or all available terms on the left if $j<h$. Set $D_0=10^{12}$.
Represent a tail by an interval $[r_1,r_2]/D_0$, initially
$[0,D_0]/D_0$ or $[0,0]$ on the left when $j<h$. Prepending
a digit $x$ maps this pair of integers to
\[
 \left(\left\lfloor\frac{D_0^2}{D_0x+r_2}\right\rfloor,
       \left\lceil\frac{D_0^2}{D_0x+r_1}\right\rceil\right)
\]
by monotonicity of $z\mapsto1/(x+z)$. Thus process each retained
string from its last digit to its first. With resulting pairs
$(b_1,b_2)$ for $u$ and $(f_1,f_2)$ for $t$, set
\begin{align*}
 L_1&=K(D_0\lambda+b_1+f_1),&
 L_2&=(K+1)(D_0\lambda+b_2+f_2),\\
 Y_0&=BD_0g^2,&
 \Delta&=\max(0,L_1-Y_0,Y_0-L_2).
\end{align*}
We have $L_1\le BD_0\kappa s\le L_2$, so a solution requires
$\Delta\le10^4D_0$. For every $h$ the same indices entering the
two-sided calculation are tested. The counts are
\[
\begin{array}{l|r}
 \text{condition}&\text{count}\\\hline
 0\le j<H,\ j\text{ even}&19414476\\
 g>0,\ (g,6)=1&16335382\\
 \text{also the two inequalities for }\lambda&5118157\\
 \text{also the residue modulo }12&639543\\\hline
 h=1&186268\\
 h=2&29259\\
 h=4&1302\\
 h=8&1\\
 h=48&0
\end{array}
\]
For $h=48$ the least $\lfloor\Delta/D_0\rfloor$ is $769810487$
at $j=18983118$, $g=1$. This exceeds $10000$.
The integer interval products fit in unsigned $128$ bits:
both $BD_0\,65536^2$ and $(K+1)D_0(2^{32}+2)$ are less than
$2^{128}$, and negative differences are avoided by comparisons.
The matrix products and endpoint checks use unbounded integers.
The files \texttt{digits.py}, \texttt{quotients.py} and
\texttt{check.cpp} in \texttt{phase/} implement the calculation.
Finally $\lfloor20000000/14\rfloor=1428571$, giving the assertion
on the remaining tail.
\end{proof}

\subsection{An exact Farey interval criterion at a fixed order}
\label{sec:farey-exact}
For a positive integer $M$ let $\mathcal F_M$ be the increasing list
of reduced fractions in $[0,1]$ of denominator at most $M$, including
$0/1$ and $1/1$. Denote the two neighbours of the irrational $t$
in this list by $a_-/b_-$ and $a_+/b_+$, in increasing order.
An advantage of using these neighbours is that the last continued
fraction digit needed for a test may be arbitrarily large.

Keep \eqref{eq:admit-q} and \eqref{eq:admit-tail}, before testing
$d_*$. For each integer $b\ge0$ recompute all quantities in
Theorem~\ref{thm:beta-window} at order $b$, including $h,\tau$,
$\varphi_{3n}$ and the iterates of \eqref{eq:beta-iteration}.
Write
\[
 d^{[b]}=\frac2\pi(z_{b+1}^*-\varphi_{3n}),\quad
 H_b=\exp\big((1+b/12)n/10^{11}\big),\quad
 Y=9^{3n}.
\]
When $1/(5q)<d^{[b]}<1/(2q)$ put
$s^{[b]}=g/(Qd^{[b]})$ and $t^{[b]}=s^{[b]}-\lambda-u$.
If the indicated inequality fails, count the test below as failed.

\begin{theorem}[Two-sided Farey test]\label{thm:farey-exact}
Choose any $M\le H_b$. If $D(n)=0$, then $t^{[b]}$ is defined and
\begin{equation}\label{eq:farey-interior}
                  \frac{a_-}{b_-}<t^{[b]}<\frac{a_+}{b_+}.
\end{equation}
Conversely, if $b_-b_+\ge Y$, then \eqref{eq:farey-interior} implies
$D(n)=0$. In particular the single choice
\[
                   b=8\cdot10^{12},\qquad M=Y
\]
gives an equivalence for every candidate without hypotheses on
the sizes of later partial quotients.
\end{theorem}
\begin{proof}
For necessity write $\sigma_n=2^{-bn}$ and
$\delta=\pi d/2+\varphi_{3n}$. At a solution the exact identity
\eqref{eq:beta-test-f} and \eqref{eq:beta-integer} give
\[
    |f(\delta)|<2^{2-n/3}\sigma_n\tau,\qquad
    |z_{b+1}^*-z_*|\le2h^{b+2}\le2\sigma_n h^2 .
\]
Here $h<2^{-n}$, and $z_*$ is the fixed point at this order.
As in Theorem~\ref{thm:joint-tail}, using $|f'|>1/2$ between
$\delta$ and $z_*$ and $h^2/\tau<328 n^{-3/2}9^{-n}$ gives
\[
 |d-d^{[b]}|\le(2/\pi)(2|f(\delta)|+2\sigma_n h^2)
                      <2^{-n/4}\sigma_n\tau .
\]
Since $1/(4q)<d<1/(3q)$ and $\tau<37n^{3/2}/Y$ uniformly in
$b$, the target is defined. The same subtraction of reciprocals
now gives
\[
 |t-t^{[b]}|
  =\frac{Qs s^{[b]}}g |d-d^{[b]}|
  <20(7n)^3\,2^{-n/4}\sigma_n\,37 n^{3/2}/Y
  <\exp(-(6+b\log 2)n).
\]
For $1\le b'\le H_b$ we have
$\log(24q^2b')\le(2+b/12)n/10^{11}$, since
$\log(1176n^2)<n/10^{11}$. By Lemma~\ref{lem:rotation-baker},
the distance of $t$ to either endpoint is greater than
$\exp(-(4+b/6)n)$. As $4+b/6<6+b\log2$, neither endpoint
can be crossed.

For the converse the factor $\sigma_n$ must be removed from
the separation estimate at a nonsolution. If $D(n)\ne0$,
integrality, \eqref{eq:beta-integer} and $L_0<1$ give
$|f(\delta)|>9\tau/10$. On the entire real axis
$|f'|\le1+h/3<2$, so
\[
 |f(z_{b+1}^*)|\le 2|z_{b+1}^*-z_*|\le4\sigma_n h^2<\tau/100.
\]
The mean value inequality therefore yields
\[
 \pi |d-d^{[b]}|=2|\delta-z_{b+1}^*|>(89/100)\tau,\qquad
 |t-t^{[b]}|>6qg^2\tau/5>1/Y .
\]
This last bound is independent of $b$.

For completeness, adjacent fractions here satisfy
$a_+b_--a_-b_+=1$ and $b_-+b_+>M$. Start with $0/1,1/1$.
Whenever the sum of the denominators is at most $M$, insert
the mediant and retain the pair bracketing $t$. The new pairs
still have determinant one by subtraction. The larger denominator
strictly increases at every step, so the procedure stops.
For any reduced $a'/b'$ strictly between the final endpoints,
\[
 b'=b_-(a_+ b'-a'b_+)+b_+(a'b_--a_- b')
              \ge b_-+b_+>M .
\]
Thus the final pair is the required one. The interval has width
$1/(b_-b_+)$, excluding the nonsolution estimate if $b_-b_+\ge Y$.
At $M=Y$ the product is at least $b_-+b_+-1\ge Y$. Finally
$(1+8\cdot10^{12}/12)/10^{11}>3\log9$ gives $Y<H_b$.

For this fixed choice the test can also be implemented with
outward rational enclosures. First enclose $d^{[b]}$ with interval
length below $1/(100q)$. If the interval is not contained in
$(1/(5q),1/(2q))$, reject, since at a solution the distance from
$d$ to either boundary is at least $1/(20q)$ and the displacement
is smaller than $1/(100q)$. Otherwise refine the enclosure for
$t^{[b]}$ until its length is smaller than $2^{-(10+b)n}$.
At a solution the distance to either Farey endpoint exceeds
\[
 e^{-(4+b/6)n}-e^{-(6+b\log2)n}>2^{-(10+b)n}.
\]
Consequently containment of the entire resulting interval strictly
between the endpoints is equivalent to equality, including when
a nonsolution gives a target exactly on an endpoint. The comparisons
with $t$ terminate because $t$ is irrational. This establishes a
finite criterion, with no assertion of computational efficiency.
\end{proof}

The order in the last assertion is independent of $n$. The required
denominator bound and the lengths of the sums defining the target
still grow with $n$. In particular the equivalence does not itself
separate the target from every possible Farey interval.

\subsection{A factorization at the regular singular point}
In this calculation only, $\Theta$ denotes the Euler operator and
$P$ is a polynomial. We include the algebra so that the continued
fraction test requires no result on digital valuations.

Use the formal series $A(z)=\sum_{j\ge0}a_jz^j$,
the operator $\Theta=z\,d/dz$ and the polynomial $P=1-14z+81z^2$.
The recurrence says $\mathcal L A=0$, where
\[
 \mathcal L=\Theta^3-z(2\Theta+1)(7\Theta(\Theta+1)+3)
              +81z^2(\Theta+1)^3 .
\]
Take the square root of $P$ with constant term one and set
$S=A\sqrt P$. We claim that for any formal series $f$,
\begin{equation}\label{eq:local-factor}
 \mathcal L(Af)=PA S^{-3}(S\Theta)^3f .
\end{equation}
To verify this put $u=(\Theta P)/(2P)$ and
$q=3z(27z-2)/(4P)$. Differentiation gives
\[
 3u=\frac{-21z+243z^2}{P},\quad
 \Theta u+2u^2+4q=\frac{-13z+243z^2}{P},\quad
 2\Theta q+4uq=\frac{-3z+81z^2}{P}.
\]
These are the coefficients of $\Theta^2,\Theta,1$ in $P^{-1}\mathcal L$.
Let $Y(0)=1$ solve $\Theta^2Y+u\Theta Y+qY=0$. The series exists
uniquely over $\mathbb Q$ by division by $j^2$ at degree $j\ge1$,
since $u(0)=q(0)=0$. For $W=Y^2$,
\[
 \Theta W=2Y\Theta Y,\qquad
 \Theta^2W=2(\Theta Y)^2-u\Theta W-2qW .
\]
Differentiating once more and substituting
$\Theta^2Y=-u\Theta Y-qY$ gives
$\Theta^3 W=-3u\Theta^2 W-(\Theta u+2u^2+4q)\Theta W
 -(2\Theta q+4uq)W$. Thus $W=A$ by uniqueness in the recurrence.
Writing $w=\Theta A/A=2\Theta Y/Y$ gives
$2\Theta w+w^2+2uw+4q=0$. Set $\lambda=\Theta S/S=w+u$.
In $(PA)^{-1}\mathcal L(Af)$ the constant coefficient acting on $f$
vanishes. The coefficients of $\Theta^2f$ and $\Theta f$ are
$3\lambda$ and
\[
 3(\Theta w+w^2)+6uw+\Theta u+2u^2+4q
     =\Theta\lambda+2\lambda^2,
\]
respectively. Expanding $S^{-3}(S\Theta)^3$ gives these same
coefficients and leading coefficient one, proving
\eqref{eq:local-factor}.
\subsection{A one-sided series at an isolated candidate}
\label{sec:one-sided}
Keep the notation of Theorems~\ref{thm:beta-window} and
\ref{thm:beta-two}. In particular $l=3n$, $q=6n+1$ and $p=2k+3n$.
In this subsection take $n>10^{10000000}$ and assume
$0<q\xi-p<1/q$, as required by Corollary~\ref{cor:window}.
Write $\Gamma_*=\Gamma(3/2)$. We first determine which side of
the actual phase the truncated phases occupy. This also gives an
exact test using just the next term to set the width.

\begin{lemma}\label{lem:one-sided-jump}
Put $C_j=\operatorname{Im}(e^{\mathrm i\omega}c_j)$.
There is a constant $K=\Gamma_*\gamma\sin\theta$ such that, with
$\Lambda=-\operatorname{Im}(e^{\mathrm i\omega}K)$, we have
$1/50<\Lambda<1$. For $j\ge n$,
\[
 \left|\frac{j(j-1) C_j}{2\Lambda}-\log j\right|<300000,
 \qquad (1-4/j)C_j<C_{j+1}<C_j,\qquad C_j>0.
\]
\end{lemma}
\begin{proof}
\emph{The branch at the second endpoint.}
In the proof of Theorem~\ref{thm:beta-exact} write $u=1-w$ and
$X(w)=Y(u)/w$. Set $z=\rho w/9$, $P_0(z)=1-14z+81z^2$,
$A(z)=\sum_{a\ge0}a_a z^a$. Use $\Theta=w\,d/dw=z\,d/dz$.
Then $\mathcal D^a(wX)=w(-1)^a(\Theta+1)^a X$.
After division by $-\eta w$, \eqref{eq:beta-ode} becomes
\[
 \left(\Theta^3-z(2\Theta+1)(7\Theta(\Theta+1)+3)
                   +81z^2(\Theta+1)^3\right)X=0 .
\]
Indeed the coefficient of $w$ after division uses
$14(t+1)^3-21(t+1)^2+13(t+1)-3=(2t+1)(7t(t+1)+3)$.
Put $S_0=A\sqrt{P_0}$ with constant term one and define
$B(0)=0$, $\Theta B=S_0^{-1}-1$. Thus
$S_0\Theta(\log w+B)=1$. The factorization
\eqref{eq:local-factor} gives the full solution
\begin{equation}\label{eq:one-sided-germ}
 X(w)= A(z)\{K(\log w+B(z))^2+L(\log w+B(z))+M_0\}.
\end{equation}
Here $K,L,M_0$ are constants and the logarithm is real for positive
$w$. Indeed $S_0\Theta$ is differentiation in the indicated
coordinate. This calculation applies on the slit disc
$0<|w|\le1/4$, $|\arg w|<\pi$. To check the units there, use
$a_1=3$, $a_2=9$ and $a_3=3$. On $|z|\le1/11$ the representation
of Theorem~\ref{thm:phase-convergents-R7} gives
$|1-3z|^{-1}\le11/8$ and $|u(z)|\le256\cdot11^{-3}(11/8)^4=11/16$.
The coefficients $(4j)!/((j!)^4 256^j)$ of $H$ are bounded by one by the
multinomial theorem. Hence $|A(z)|\le(11/8)/(1-11/16)=22/5$
and Cauchy's coefficient estimate gives $|a_j|\le(22/5)11^j$. At
$r=11/36$ we have
\[
 |A-1|\le3/36+9/36^2+3/36^3+(22/5)r^4/(1-r)<1/4,\qquad
 |\Theta A|\le(22/5)r/(1-r)^2<4 .
\]
Also $|P_0-1|\le14/36+81/36^2<1/2$.
Consequently $|\sqrt{P_0}|<2$, $|S_0^{-1}-1|<3$ and
$|B|\le12|w|$, the last by applying the Schwarz lemma to
$\Theta B$ and integrating along a radius.

\emph{Determination of the quadratic coefficient.}
For complex $s$ with $\operatorname{Re}s>-1$ put
\[
 Z_s=(9\rho)^s\int_0^1 w^{s-1}Y(1-w)\,dw ,
\]
using $\log9+\mathrm i\theta$ in the power.
The germ above gives convergence there. Integration by parts as
in Theorem~\ref{thm:beta-exact} gives the recurrence at index $s$
for $\operatorname{Re}s>0$. At the endpoint $w=0$ even the term
with weight $w^{s-2}$ is integrable against $Y$ and the boundary
terms are $O(w^{\operatorname{Re}s}(1+|\log w|^2))$.
At the other endpoint the same cancellation of half-integral
powers applies. As $s$ decreases to zero along the reals,
\[
 \lim_{s\downarrow0}s^3 Z_{s-1}=\frac{2K}{9\rho},\qquad
 Z_1-3Z_0=-18K/\rho.
\]
Indeed $\int_0^1 w^{s-1}(\log w)^a\,dw=(-1)^aa!/s^{a+1}$
for $a=0,1,2$. The remaining terms at zero have an extra
factor $w$. In particular \eqref{eq:beta-exact} extends down to
$l=0$ by the recurrence at all positive integers.

For $I_j=\operatorname{Im}(\overline{Z_j}Z_{j+1})$ the real
recurrence gives $I_j=81j^3 I_{j-1}/(j+1)^3$ for $j\ge1$.
Multiplying and using $j^{3/2}F_j\to\Gamma_*$ gives
\[
 I_0=\lim_{j\to\infty}(j+1)^3 I_j/81^j
    =9\Gamma_*^2\sin\theta.
\]
Now $\operatorname{Re}(\gamma Z_0)=\Gamma_*/2$ and
$\gamma(Z_1-3Z_0)$ is purely imaginary because $a_1=3a_0$.
Taking the imaginary part of its product with $\overline{\gamma Z_0}$
gives
\[
 \gamma(Z_1-3Z_0)=18\mathrm i |\gamma|^2\Gamma_*\sin\theta .
\]
Thus $K=-\mathrm i\rho\bar\gamma\Gamma_*\sin\theta
=\gamma\Gamma_*\sin\theta$ by $(\gamma/|\gamma|)^2=-\mathrm i\rho$.

The sign of $\gamma$ matters now. In the generating-series proof
of Theorem~\ref{thm:phase-convergents-R7} the square root of
$1-u(z)$ along $z=t z_0$ is
\[
 (1+z)(1-z/z_0)^{1/2}(1-z/\bar z_0)^{1/2}/(1-3z)^2
\]
by continuation from one at zero. Both $b$ there and
$\Gamma(-1/2)$ are negative. Hence the argument of $\gamma$
is represented by
$\arg(1+z_0)+\pi/4-\theta/2-3\arg(1-3z_0)$.
The first argument is in $(-\pi/8,0)$ and the last in $(0,\pi/8)$
by comparing the absolute tangents with $1/3$.
This places the representative in $(-\pi/2,\pi/2)$,
so $\arg\gamma=\theta/2-\pi/4$.
Since $0<\omega<\pi/(2q)$, $\theta<3/4$ and
$\sin\theta=4\sqrt2/9>1/2$, we have
$-\sin(\arg\gamma+\omega)>1/3$.
Using $1/4<|\gamma|<1$ and $1/2<\Gamma_*<1$ proves the bounds
on $\Lambda$.

\emph{A bound for $L$.}
At $w=1/4$ the function $G(u)=\sum_j c_j u^j$ from
Theorem~\ref{thm:beta-exact} satisfies
$|G(3/4)|<1$ and $|G'(3/4)|<2$. Here is a finite calculation
to fix these rather loose bounds. Begin with $c_0=1$, $g=1$,
$h=0$ and $t=1$. For $j=1,\ldots,5120$ calculate $c_j$
by \eqref{eq:beta-c}, then successively set
\[
 h\gets h+jtc_j,\qquad t\gets 3t/4,\qquad g\gets g+tc_j .
\]
Writing $g=g_1+\mathrm i\sqrt2 g_2$ and $h=h_1+\mathrm i\sqrt2 h_2$,
the integer arithmetic in \texttt{coefficient\_check.py} gives
\[
 \operatorname{trunc}\big(10^4(g_1,g_2,h_1,h_2)\big)
     =(5820,-776,-11584,-77),
\]
where truncation acts towards zero on each coordinate.
For both tails the first bound from
$2^{1100}(j+1)^{64}j(3/4)^{j-1}$ is below $2^{-100}$,
and successive ratios are at most
$(3/4)(5122/5121)^{65}<4/5$. This proves the bounds.
Substituting $X=\sqrt u\,G(u)/w$ gives $|X|<4$ and
$|\Theta X|<8$. By differentiating \eqref{eq:one-sided-germ},
\[
 L=\sqrt{P_0}\big(\Theta X-X(\Theta A)/A\big)
                -2K(\log w+B),\qquad |L|<100 .
\]

\emph{The coefficients and their differences.}
Deform the Cauchy circle for $G$ to radius $R_*=1+1/128$,
slit on $[1,R_*]$. The only possible additional singularity
$1-\eta$ lies outside. The local expression \eqref{eq:one-sided-germ}
shows that the small circle about one makes zero contribution
in the limit. For a bound on the outer circle, continue the vector
of Theorem~\ref{thm:beta-exact} from $-2^{-13}$ to $-R_*$
along the negative axis and then along either arc of angle at most
$\pi$. On the radius, writing $r=|u|$, one has
$|P|\ge r/5$, $|w|\ge1$ and $|Q|+|R|+|S|<16$ for the
polynomials in \eqref{eq:beta-ode}. On the arcs $|w|\ge1/128$
and the other two bounds still hold. The same integral estimate as
before therefore bounds $|G|$ there by
\[
 2^{28}\exp\{80\log(2^{13}R_*)+4\cdot80\cdot128\}<2^{100000}.
\]
Here the letter $R$ in the sum denotes the coefficient of
$\mathcal D$ in \eqref{eq:beta-ode}.

At $u=1+t$ for $0<t<1/128$, the upper edge has
$\log w=\log t-\mathrm i\pi$ and the lower edge has
$\log w=\log t+\mathrm i\pi$. The upper minus lower value of
$G$ divided by $2\pi\mathrm i$ is therefore
\[
 J(t)=t(1+t)^{-1/2} A(-\rho t/9)
            \{2K(\log t+B(-\rho t/9))+L\}.
\]
By Schwarz's lemma $|A-1|\le t$ here. From
$|B|\le12t$, $|K|<1$, $|L|<100$ and $t|\log t|<1$ we get
\[
 \left|\operatorname{Im}(e^{\mathrm i\omega}J(t))
             -2\Lambda t\log(1/t)\right|<200t.
\]
The cut weight for $C_j$ is $(1+t)^{-j-1}$ and for
$C_j-C_{j+1}$ it is $t(1+t)^{-j-2}$. Write $s=1,2$ for the
two cases and $D_{j,1}=C_j$, $D_{j,2}=C_j-C_{j+1}$.
The corresponding masses after including the factor $t$ are
\[
 B(s+1,j-1)=\int_0^\infty \frac{t^s\,dt}{(1+t)^{j+s}} .
\]
Inserting $\log(1/t)$ multiplies this integral by $H_{j-2}-H_s$,
where $H_m=\sum_{i=1}^m1/i$. Indeed substitute $v=t/(1+t)$
and differentiate the beta integral in its second parameter minus
its first. The difference of logarithmic gamma derivatives is the
stated harmonic difference by $\Gamma(x+1)=x\Gamma(x)$.

The total error from the exterior arc and the extension of the
logarithmic term to infinity is at most
\[
 2^{100002}R_*^{-j}+2R_*^{-j/2}
      \int_0^\infty \frac{t^s(t+1/t)}{(1+t)^{s+5}}\,dt
 < B(s+1,j-1).
\]
Indeed $|\log t|\le t+1/t$, the displayed integral is at most
two by the beta formula, $\log R_*>1/129$ and for $j\ge10^9$
one has $j/258>100010+3\log j$ by differentiation.
Consequently
\[
 \left|\frac{D_{j,s}}{B(s+1,j-1)}
             -2\Lambda(H_{j-2}-H_s)\right|<201 .
\]
As $\log j>2\cdot10^7$ and
$|H_{j-2}-H_s-\log j|<3$, the quotient lies between
$0.99$ and $1.01$ times $2\Lambda\log j$.
The claimed first bound follows too, since $201/(2\Lambda)+3<300000$.
Dividing the estimates for $s=2,1$ and using the beta ratio
$2/(j+1)$ proves $0<C_j-C_{j+1}<4 C_j/j$.
\end{proof}

Put $T_J=\operatorname{Im}(e^{\mathrm i\omega}F_l[J])$,
$T_\infty=\operatorname{Im}(e^{\mathrm i\omega}F_l)$, and
\[
 U_J=C_J B(J+3/2,l-1),\qquad
 T_J^-=T_J,\qquad T_J^+=T_J+2U_J .
\]
These quantities refer to the exact angle $\omega$, before adding
the phase correction of Theorem~\ref{thm:beta-window}.

\begin{theorem}[Nested intervals and a finite algebraic test]
\label{thm:one-sided-test}
For $J\ge n$ the lower endpoints strictly increase and the upper
endpoints strictly decrease towards $T_\infty$. More precisely
\[
 (1-6/l)U_J<T_\infty-T_J<U_J .
\]
Let $J_*$ be the first $J\ge l$ with $4\cdot9^l U_J<1$.
Then $l<J_*\le3l$. Put
\[
 T_{\rm low}=(-1)^k 9^{-2n}
     \operatorname{Re}\left(e^{\mathrm i((n+1/2)\theta-\pi/4)}
                   F_n[3n]\right).
\]
For any candidate left by Theorem~\ref{thm:beta-two} satisfying
the initial angle restriction of this subsection,
\begin{equation}\label{eq:one-sided-stop}
 D(n)=0\quad\Longleftrightarrow\quad
          T_{J_*}^-<T_{\rm low}<T_{J_*}^+ .
\end{equation}
If $T_{\rm low}$ lies outside any earlier interval with
$n\le J<J_*$, the candidate is already excluded.
All endpoint comparisons, including the stopping condition, are
over $\mathbb Q(\sqrt2)$.
\end{theorem}
\begin{proof}
Set $b_i=B(J+i+3/2,l)$. Summing the geometric series under
the integral and then its derivative gives
\[
 \sum_{i\ge0} b_i=B(J+3/2,l-1),\qquad
 \frac{\sum_{i\ge0}i b_i}{\sum_{i\ge0} b_i}
                =\frac{J+3/2}{l-2}.
\]
By Lemma~\ref{lem:one-sided-jump} and telescoping,
$0\le C_J-C_{J+i}\le4iC_J/J$, strictly positive if $i>0$.
Thus $T_\infty-T_J=\sum_{i\ge0}C_{J+i}b_i$ lies between the
asserted bounds, using $4(J+3/2)/(J(l-2))<6/l$.
The increment of $T_J$ is $C_J b_0>0$ and
$U_{J+1}<U_J-C_J b_0$. This proves nesting.
The widths tend to zero since $C_J\to0$ and the beta factor is bounded.

At $J=l$, $C_J>J^{-2}$. Integrating from $2/5$ to $1/2$ gives
$B(l+3/2,l-1)>(4/25)^l/20$, hence $4\cdot9^l U_l>1$.
At $J=3l$, $C_J<1$ and
\[
 B(3l+3/2,l-1)\le(27/256)^{l-2}
\]
by maximizing $u^3(1-u)$ on $[0,1]$.
Since $243/256<1$, the stopping condition holds there.
For $J\ge l$,
\[
 U_{J+1}/U_J>(1-4/J)(J+3/2)/(J+l+1/2)>1/3,
 \qquad 1/12<9^l U_{J_*}<1/4 .
\]
By the same maximum,
\[
 9^n E_n[3n]\le 2^{1876}n^{64}(243/256)^n<1/1000.
\]
Indeed $64!\le2^{384}$, $3n+1\le4n$, $(256/27)^{66}<2^{264}$,
and $(243/256)^{16}<1/2$.
By \eqref{eq:beta-exact}, \eqref{eq:beta-phase-identity} and
the sign of $\gamma$ established above,
\[
 \left|9^l(T_\infty-T_{\rm low})-
          \frac{(-1)^kD(n)}{L_0}\right|<1/1000,
 \qquad L_0=2|\gamma|/\Gamma_*<1 .
\]
When $D(n)=0$, each endpoint is farther from $T_\infty$ than
$9^{-l}/1000$ by the two-sided bound and the minimality of $J_*$.
Conversely if $T_{\rm low}$ lies between the endpoints,
$9^l|T_\infty-T_{\rm low}|\le 2\cdot9^lU_{J_*}<1/2$.
The displayed estimate and integrality imply $D(n)=0$.
The earlier exclusion follows by nesting. Finally
\[
 e^{\mathrm i\omega}=(-1)^k\rho^{3n}
    \frac{2\sqrt2+\mathrm i}{3}\frac{1+\mathrm i}{\sqrt2},
 \qquad
 e^{\mathrm i((n+1/2)\theta-\pi/4)}
   =\rho^n\frac{2\sqrt2+\mathrm i}{3}\frac{1-\mathrm i}{\sqrt2}.
\]
All finite beta terms are in $\mathbb Q(\mathrm i\sqrt2)$,
so the real comparisons are as claimed.
\end{proof}

\begin{corollary}[Two truncation scales]\label{cor:one-sided-cross}
Put $\mathcal H(x)=(1+x)\log(1+x)-x\log x$ for $x>0$ and
define $x_1,x_2$ by $\mathcal H(x_1)=2\log9/3$,
$\mathcal H(x_2)=\log9$. Both are in $(1,3)$ since
$\mathcal H(1)=\log4$, $\mathcal H(3)=\log(256/27)$ and
$\mathcal H'(x)=\log(1+1/x)>0$. Then
\[
 J_*=x_2l-\frac{(5/2)\log l-\log\log l}{\mathcal H'(x_2)}+O(1).
\]
For an actual solution let $J_{\rm sign}$ be the first $J\ge l$
with $0\notin[T_J^-,T_J^+]$. The interval then lies below zero
if $P'\equiv2Q'\bmod3$ and above zero otherwise, and
\[
 J_{\rm sign}=x_1l-\frac{\log l-\log\log l}{\mathcal H'(x_1)}+O(1).
\]
The errors are uniform in the candidates.
\end{corollary}
\begin{proof}
For $1\le x=J/l\le3$, Stirling's formula gives
\[
 B(J+3/2,l-1)=
 \sqrt{2\pi}\frac{J^{J+1}l^{l-3/2}}{(J+l)^{J+l}}
  (1+O(1/l))=\sqrt{2\pi}x l^{-1/2}e^{-l\mathcal H(x)}(1+O(1/l)).
\]
Lemma~\ref{lem:one-sided-jump} therefore yields
\[
 \log U_J=-l\mathcal H(x)-(5/2)\log l+\log\log l+O(1).
\]
At $J_*$ this equals $-l\log9+O(1)$.
At a solution Theorem~\ref{thm:beta-window} and the sign rule of
Corollary~\ref{cor:beta-unique-g} determine the sign of $T_\infty$.
Indeed in that theorem the difference between $T_\infty$ and the
truncated imaginary part at $b=0$ is at most
$9^{-l}2^{-l/3}$ by \eqref{eq:beta-loss}. By
\eqref{eq:beta-sharp}, $h/6<|\delta|<3h$ and
$|\sin\delta|\ge2|\delta|/\pi$ for this small $\delta$, the latter
imaginary part has magnitude comparable to $l^{-3/2}9^{-2l/3}$.
Hence the same sign and order apply to $T_\infty$.
Equivalently one may substitute $F_n$ in \eqref{eq:beta-exact}
and use the three cosines in the sign proof.

The two distances of $T_\infty$ from the endpoints each equal
$U_J(1+O(1/l))$ by Theorem~\ref{thm:one-sided-test}.
The formula for $\log U_J$ at the ends $x=1,3$ puts the crossing
strictly after $l$ and at or before $3l$ for large $l$.
Since successive widths decrease by a factor less than three,
\[
 \log U_{J_{\rm sign}}=-(2l/3)\log9-(3/2)\log l+O(1).
\]
For either index the mean value theorem and the lower bound
$\mathcal H'(x)\ge\log(4/3)$ give $J-x_i l=O(\log l)$.
Taylor expansion now has error $O((\log l)^2/l)$ in
$l\mathcal H(J/l)$, proving both formulas.
\end{proof}

The sign restriction and the comparison with $T_{\rm low}$ occur
at different scales. In particular ruling out the required sign at
the first crossing excludes an isolated candidate without performing
the longer comparison. The resulting procedure is finite at each
index. It does not bound all indices that reach that comparison.

\section*{Code and reproducibility}
The R10 computational supplement is identified by
\href{https://doi.org/10.5281/zenodo.25673406}{doi:10.5281/zenodo.25673406}
\cite{R10Code}. For this article, the directory
\texttt{Paper-III/checks/} contains the phase-enclosure and continued-fraction programs, beta and coefficient checks, arithmetic logs and hashes of generated inputs.
The paths to the revision files below are relative to that directory
(unless the \texttt{checks/} prefix is explicitly given).
The README and SHA-256 manifest describe the inputs and replay scope.

The historical version 1 programs and outputs remain in the earlier
Zenodo deposit at\par\noindent\href{https://doi.org/10.5281/zenodo.25642275}{doi:10.5281/zenodo.25642275}.
The older files for this part are in \texttt{ternary\_equality/} of that archive.
References to original computations retain their original paths; the
R10 supplement does not replace or redistribute the historical archive.

The finite part of Theorem~\ref{thm:uniform-cubic-certificate}
uses \texttt{endpoints.py} and \texttt{fast.cpp} for the large
interval and \texttt{verify\_delta.cpp} for the first ten million
indices. The supplement includes the exact commands, the precision
runs, and the checksum of the modular recurrence. The independent check \texttt{critical.cpp}
uses the full integer product $B g^2 Q_j(Q_jA-P_jS)$ divided by $S$
at the closest retained row and at $j=1480320$, $g=1$. At the latter
row the floor is $309483729792821$ and $Q_j\equiv2\bmod4$.
This row illustrates why the parity check matters. Its distance
to $\kappa$ before scaling by $B$ lies between $3.88\cdot10^{-9}$
and $3.90\cdot10^{-9}$, but it cannot correspond to $q=2l+1$.
The file \texttt{verify\_phase\_coefficients.py} checks the rational arithmetic
of the determinant argument in $\mathbb Q(\sqrt{-2})$.

The program \texttt{verify\_four\_point.py} checks the fifth-order
centered expansion and the rational determinant bounds.
The directory \texttt{independent/} contains a second implementation
written for the revision of December 2026 without reference to the
programs above. The script \texttt{cfcert.py} recomputes
$\lfloor\xi S\rfloor$ with ball arithmetic and expands the continued
fraction exactly by Lehmer blocks with two bounding fractions, and
\texttt{cfscan.c} repeats the scan of the convergents. For the three rows
of the table in the proof of Theorem~\ref{thm:uniform-cubic-certificate}
the counts agree exactly. The smallest distances, $10172537532.8$,
$117993092.9$ and $79250554.6$ in units of $10^{-15}$, exceed the
certified lower bounds by less than fourteen units, as the directed
rounding allows, and the last one occurs at the same index $j=10452514$
with $g=1$. All $19\,406\,713$ partial quotients of the supplied prefix
agree. The script \texttt{exact\_checks.py} derives the coefficients of
the phase expansion in $\mathbb Q(\sqrt{-2})$.
The script \texttt{r4\_arch\_checks.py} tests the constants, $448$
synthetic triples at the endpoints of the permitted errors and
$21$ denominator calculations for the integral.
\paragraph{Tests for individual indices.}
In \texttt{beta\_checks.py} a five-coordinate vector stores the last
four terms $c_jB(j+3/2,l)/B_l$ and their running sum.
Multiplying \eqref{eq:beta-c} by $B(j+3/2,l)/B_l$ gives a
transition in $\mathbb Q(\mathrm i\sqrt2)$ using the beta ratios
of Corollary~\ref{cor:beta-early}. Clearing the denominators at
each step and multiplying the resulting matrices in a balanced tree
implements the exact comparison. The option \texttt{--direct}
uses $n=1024$ and $J=24576$ at both $l=n,3n$.
Direct integer products give $9^lE_l[J]<2^{-\lfloor l/16\rfloor}$
in these two cases. The form $M+N\sqrt2$ at this truncation lies
strictly between $3D(n)^2$ and $4D(n)^2$, where the square computed
by the original recurrence has $19433$ binary digits. The smaller
examples in the default check compare only the finite arithmetic.

The file \texttt{quotients.py} verifies the endpoints and the
short list in Theorem~\ref{thm:beta-two}.
For Theorem~\ref{thm:phase-extension}, \texttt{phase/} contains
the real ball calculation, the continued fraction generator and
the independent integer verification of both endpoints and all
interval comparisons. The large continued-fraction inputs are regenerated from the supplied scripts; the recorded SHA-256 digests are included. The programs use Python with python-flint,
NumPy and C++ with GMP. The check of $5120$ recurrence steps
in Lemma~\ref{lem:one-sided-jump} is in \texttt{coefficient\_check.py}.
\par\vspace{0pt plus 4\baselineskip}
\paragraph{A second enclosure of the rotation.}
The proof of Theorem~\ref{thm:phase-extension} uses the arcsine
enclosure. We additionally checked its first $N'=79800512$ binary
fractional digits by a different formula with the same arithmetic
library. Here we supply the error estimate for that check.

Let $r=2^{-N'-80}$, $z=r\overline\rho$ and write
$\operatorname{AGM}(a,b)$ for the common limit obtained by replacing
$(a,b)$ simultaneously by $((a+b)/2,\sqrt{ab})$, with the principal
square root. For $|\arg z|<\pi/4$ we use
\[
 I(z)=\int_0^\infty\frac{dt}{\sqrt{1+t^2}\sqrt{1+z^2t^2}}
             =\frac{\pi}{2\operatorname{AGM}(1,z)}.
\]
For positive $a,b$ put $y=(x-ab/x)/2$. Then
\[
 (x^2+a^2)(x^2+b^2)=4x^2(y^2+(a+b)^2/4),\qquad
 dy=\sqrt{y^2+ab}\,dx/x.
\]
The image of $0<x<\infty$ is the real line. By evenness, the
integral of $dx/\sqrt{(x^2+a^2)(x^2+b^2)}$ over the positive
axis is invariant under the indicated replacement. The two means
converge to the same positive number, and the integrands are
bounded by $1/(x^2+\min(a,b)^2)$. The limiting integral is
$\pi/(2\operatorname{AGM}(a,b))$. Inverting $x=1/t$ gives the
formula for $I$ with $a=1$, $b=z>0$.

To continue into the sector, both arguments stay between the
previous arguments and their difference in angle at least halves
at every step, since the geometric mean has the midpoint angle.
If the old difference is $\delta$, projection onto its bisector
bounds the new minimum modulus below by the previous minimum
times $\cos(\delta/2)$. The product of these factors stays
positive locally uniformly since $\sum_{j\ge1}4^{-j}<\infty$
and $-\log\cos x=O(x^2)$ near zero. Also
\[
 |(a+b)/2-\sqrt{ab}|=|\sqrt a-\sqrt b|^2/2\le|a-b|/2
\]
because $|\sqrt a-\sqrt b|\le|\sqrt a+\sqrt b|$ in the sector.
Thus the arithmetic means have summable increments and both
sequences converge locally uniformly to a nonzero analytic
function. The integral is analytic there by domination on compact
subsets, using $\operatorname{Re}(z^2)>0$. The identity theorem
now gives the formula throughout the sector.

Along the arc $z'=re^{-\mathrm i v}$, $0\le v\le\theta$, we have
$\operatorname{Re}((z')^2)\ge17r^2/81$, since $\cos(2\theta)=17/81$.
Differentiation under the integral gives
\[
 z'I'(z')=-\int_0^\infty
       \frac{(z')^2}{(1+(z')^2t^2)^{3/2}}\frac{t^2}{\sqrt{1+t^2}}\,dt .
\]
Replacing the last factor by $t$ gives $-1$, by evaluation of
$(1+(z')^2t^2)^{-1/2}$ at the two ends. The difference of the
factors is between zero and one by rationalization. Hence
\[
 |z'I'(z')+1|\le r^2\int_0^\infty
       (1+17r^2t^2/81)^{-3/2}\,dt=9r/\sqrt{17}<3r.
\]
Integrating $-{\rm i}z'I'(z')$ along the angular parameter, with
$I(r)$ real and $3\theta<\pi$, gives
\[
 \left|\xi-\frac12-\operatorname{Im}
        \frac{1}{2\operatorname{AGM}(1,r\overline\rho)}\right|<r .
\]
At precision $N'+192$, \texttt{phase/enclose.py} adds the error
interval $[-r,r]$ before scaling by $2^{N'}$. The unique floor
has residue $910614522$ modulo $1000000007$. Comparing the full
integer with $\lfloor A/2^{N-N'}\rfloor$ gives equality. This
additional check covers a prefix only. Repeating the integer checks on this shorter
enclosure certifies the first $23296000$ partial quotients and
confirms the exclusion through $10^{12000000}$. The longer
calculation does not rely on this comparison.

\clearpage
\section*{Provenance}
OpenAI's ChatGPT and Codex assisted with derivations, exposition, code
and the reorganization of the source manuscript. Claude assisted with
checks on the earlier version. The verification material records
finite computations and consistency tests. It does not certify all
the arguments. No complete independent human review or formal
verification is claimed.


\begin{thebibliography}{99}\normalsize
\raggedright
\bibitem{Gorodetsky2023}
O.~Gorodetsky,
\emph{New representations for all sporadic Ap\'ery-like sequences, with
applications to congruences},
Exp. Math. \textbf{32} (2023), no.~4, 641--656.
\href{https://doi.org/10.1080/10586458.2021.1982080}{doi:10.1080/10586458.2021.1982080}.
\bibitem{BMPR7lacuna}
Y.~Baryshnikov, S.~Melczer and R.~Pemantle,
Asymptotics of multivariate sequences in the presence of a lacuna,
Ann. Inst. H. Poincar\'e D \textbf{12} (2025), 143--187.
\href{https://doi.org/10.4171/AIHPD/182}{doi:10.4171/AIHPD/182}.
\bibitem{DLMFClausen}
F.~W.~J. Olver et al., eds.,
\emph{NIST Digital Library of Mathematical Functions},
Eqs.~\href{https://dlmf.nist.gov/15.8.E4}{15.8.4}
and \href{https://dlmf.nist.gov/16.12.E2}{16.12.2}.
\bibitem{FStransfer} P. Flajolet and R. Sedgewick, \emph{Analytic Combinatorics},
Cambridge University Press, 2009, Theorem VI.5. \href{https://doi.org/10.1017/CBO9780511801655}{doi:10.1017/CBO9780511801655}.
\bibitem{Beukers1979Disc}
F. Beukers, A note on the irrationality of $\zeta(2)$ and $\zeta(3)$,
\emph{Bull. London Math. Soc.} \textbf{11} (1979), 268--272.
\href{https://doi.org/10.1112/blms/11.3.268}{doi:10.1112/blms/11.3.268}.
\bibitem{JRT2023Disc}
D. R. Johnston, O. Ramar\'e and T. Trudgian,
An explicit upper bound for $L(1,\chi)$ when $\chi$ is quadratic,
\emph{Res. Number Theory} \textbf{9} (2023), article 72.
\href{https://doi.org/10.1007/s40993-023-00476-4}{doi:10.1007/s40993-023-00476-4}.
\bibitem{Zudilin2014Disc}
W. Zudilin, Two hypergeometric tales and a new irrationality measure
of $\zeta(2)$, \emph{Ann. Math. Qu\'ebec} \textbf{38} (2014), 101--117.
\href{https://doi.org/10.1007/s40316-014-0016-0}{doi:10.1007/s40316-014-0016-0}.
\bibitem{Giraudin2026Disc}
D. Niedbala Giraudin, A new upper bound for the irrationality exponent
of $\zeta(2)$, preprint (2026).
\href{https://doi.org/10.48550/arXiv.2610.02912}{arXiv:2610.02912}.
\bibitem{BW93}
A.~Baker and G.~W\"ustholz, \emph{Logarithmic forms and group varieties},
J. Reine Angew. Math. \textbf{442} (1993), 19--62.
\href{https://doi.org/10.1515/crll.1993.442.19}{doi:10.1515/crll.1993.442.19}.
\bibitem{WustholzSurvey}
G.~W\"ustholz, \emph{One century of logarithmic forms},
in \emph{A Panorama of Number Theory or The View from Baker's Garden},
Cambridge University Press, 2002, pp.~1--10.
\href{https://doi.org/10.1017/CBO9780511542961.002}{doi:10.1017/CBO9780511542961.002}.
\href{https://assets.cambridge.org/97805218/07999/excerpt/9780521807999_excerpt.pdf}{Publisher's excerpt, pp.~5--6}.
\bibitem{parentC}
S.~Pineda Montoya and V.~Men\dj u\v{s}i\'c,
\emph{Small coefficients and the ternary equality for the
Almkvist--Zudilin numbers},
\href{https://hexagonmath.org/pdf/2612.08046v1}{Hexagon 2612.08046v1} (2026).
\bibitem{R10Code}
S. Pineda Montoya and V. Men\dj u\v{s}i\'c,
\emph{Code, data and verification certificates for Ap\'ery-like and Almkvist--Zudilin sequences: five research manuscripts},
R10 computational supplement, Zenodo, 2026.
\href{https://doi.org/10.5281/zenodo.25673406}{doi:10.5281/zenodo.25673406}.
\end{thebibliography}
\end{document}